%% file: moments.tex
\documentclass[11pt,a4paper]{article}
\newcommand{\PaperTitle}{Growing moments and sample paths of random multiplicative functions at polynomial values}
\newcommand{\TitleLines}{Growing moments and sample paths of random\\[.12em] multiplicative functions at polynomial values}
\newcommand{\ShortTitle}{Random multiplicative functions at polynomial values}
\input{style.tex}

\newcommand{\calP}{\mathcal P}
\newcommand{\calS}{\mathcal S}

\newcommand{\calK}{\mathcal K}

\newcommand{\sgnE}{\mathrm{E}}
\newcommand{\sgnR}{\mathrm{R}}
\newcommand{\ste}{\mathrm{U}}

\newcommand{\trp}{^{\mathsf T}}
\newcommand{\LL}{\log\log}

\begin{document}
\frontmatterRMF
\begin{abstract}
Let \(f\) take independent fair signs at the primes and extend completely
multiplicatively. For a fixed separable integer polynomial \(P\) of degree
at least two, with positive leading coefficient and irreducible factors
of degrees at most three, we count the tuples for which
\(\prod_{j\le r}P(n_j)\) is a nonzero square and the indices cannot be
paired. For \(n_j\le N\) the bound is \(O(N^{r/2-c})\), with a fixed
\(c>0\) up to \(r\le(\log N)^\kappa\) for some \(\kappa>0\). There is no
cutoff on the square parts. The argument splits a relation into two
groups of nearly equal size. Either their reduced products give two
useful congruences, or one pair has a small rational ratio. The resulting
matrix estimate closes an induction on the moments. We extend the
comparison to mixed moments on short intervals and to bounded
observations of random multiplicative functions with values in compact
abelian groups. For real projections with asymptotically linear variance
we obtain the functional law of the iterated logarithm, Chung's constant,
the Darling--Erd\H{o}s law and an integral test. For Steinhaus angles
along a polynomial with at least two distinct roots we couple the
empirical distribution on selected intervals to a Kiefer process and
determine the law of its records. For complete signs in higher degree
we isolate the square-divisor estimate and give a deduction from a
moving binary form inequality.
\end{abstract}
\begingroup\small\linespread{.94}\selectfont
\tableofcontents
\endgroup
\input{introduction.tex}
\input{setup.tex}
\input{arithmetic.tex}
\input{cut.tex}
\input{moments-proof.tex}
\input{responses.tex}
\input{coupling.tex}
\input{iterated.tex}
\input{records.tex}
\input{boundary.tex}
\input{affine.tex}
\input{empirical.tex}
\input{empirical-laws.tex}

\appendix
\input{sieve.tex}
\section*{AI assistance and verification}
OpenAI Codex (GPT-6) developed the arguments, drafted and revised the text,
searched the literature, prepared the files and performed the internal
reviews. Lean 4 with Mathlib was used to check finite statements about
the two central levels, the overlap inequalities including a weighted
mass estimate, the matrix bound and the absorption of the current energy. The arithmetic estimates and
probabilistic limit arguments are given as written proofs. No independent
review or full formal verification is claimed.
\phantomsection\addcontentsline{toc}{section}{References}\input{references.tex}
\end{document}

%% file: style.tex
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,top=27mm,bottom=29mm,left=29mm,right=29mm,headheight=14pt,headsep=6mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{xcolor,booktabs,enumitem,fancyhdr}
\usepackage{titlesec}
\usepackage{hyperref}
\definecolor{ink}{HTML}{182E42}
\definecolor{link}{HTML}{155474}
\hypersetup{colorlinks=true,linkcolor=link,urlcolor=link,citecolor=link,
  pdfauthor={Brice Pouly},pdftitle={\PaperTitle},bookmarksnumbered=true,bookmarksopen=false}
\setlist{nosep,topsep=.4em,leftmargin=*}
\titleformat{\section}{\normalfont\large\bfseries\color{ink}}{\thesection}{.8em}{}
\titleformat{\subsection}{\normalfont\normalsize\bfseries\color{ink}}{\thesubsection}{.7em}{}
\titlespacing*{\section}{0pt}{2.8ex plus .9ex minus .3ex}{1.3ex plus .4ex}
\titlespacing*{\subsection}{0pt}{2.2ex plus .7ex minus .2ex}{.8ex plus .2ex}
\newcommand{\frontmatterRMF}{%
 \thispagestyle{plain}
 \begin{center}
 {\LARGE\bfseries\color{ink}\TitleLines\par}
 \vspace{.9em}{\large Brice Pouly\par}
 \vspace{.45em}{\small Research and writing with AI assistance\par}
 \end{center}\vspace{.25em}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newtheorem{hyp}[thm]{Hypothesis}
\theoremstyle{remark}

\numberwithin{equation}{section}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\sfk}{sf}

\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}

\newcommand{\eps}{\varepsilon}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\N}{\mathbb N}
\newcommand{\T}{\mathbb T}
\newcommand{\one}{\mathbf1}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\oa}[2]{\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/#1}{#2}}

%% file: introduction.tex
\section{How far does the Gaussian law persist?}\label{sec:intro}

Give each prime an independent fair sign, and extend the signs by
\(f(ab)=f(a)f(b)\). Consider the path of
\[
 S_N(P)=\sum_{\substack{1\le n\le N\\P(n)>0}} f(P(n)).
\]
For \(P(n)=n^2+1\), every summand has modulus one. Yet the values at
\(n=1\) and \(n=7\) coincide, since \(50=25\cdot2\). Even when no two
summands coincide as random variables, their product can be identically
one. How many of these relations can be retained before the Gaussian
prediction fails for a high moment, a very small maximum or a record
over many scales?

For \(n_1,\ldots,n_r\) call the list \emph{paired} if each integer occurs
an even number of times. Paired lists are precisely the contributions to
the moment of a sum of independent fair signs. For completely
multiplicative signs one has the additional contributions detected by
\[
 \EE\prod_{j=1}^r f(P(n_j))
   =\one_{\prod_j P(n_j)\text{ is a square}}\qquad(P(n_j)>0).
\]
Our first result bounds all the additional contributions together.
All logarithms are natural unless a base is indicated.

\begin{thm}\label{th:opening}
Let \(P\in\Z[X]\) be separable, with positive leading coefficient,
degree at least two and all irreducible factors over \(\Q\) of degree
at most three. There are \(c,\kappa>0\), depending only on \(P\), such
that uniformly for integers \(1\le r\le(\log N)^\kappa\),
\begin{equation}\label{eq:opening}
 \#\left\{(n_1,\ldots,n_r)\in[1,N]^r\cap\Z^r :
  \begin{array}{l}
  \prod_j P(n_j)\text{ is a nonzero square},\\
  (n_1,\ldots,n_r)\text{ is not paired}
  \end{array}\right\}\ll_P N^{r/2-c}.
\end{equation}
For a real standard normal \(Z\), after reducing \(c\) if necessary,
\[
 \EE\big(S_N(P)/\sqrt N\big)^r=\EE Z^r+O_P(N^{-c}).
\]
\end{thm}

In particular the count of distinct quadruples is \(O_P(N^{2-c})\).
The estimate covers, for example, \(P(X)=X^3+2\) and products of
arbitrarily many distinct linear factors. For \(r=4\) this gives the
unrestricted higher-degree analogue, with a smaller saving, asked for
after \cite[Proposition 6.1 and p.~5]{BWX}. For \(r=2\) it bounds
collisions between different indices. The power saving in the normalized
moment is absolute even as the Gaussian moment grows.

\subsection{A relation one can split by hand}

Write \(\sfk(m)\) for the positive squarefree integer with \(m/\sfk(m)\)
a square. Consider the example in \cite[\S1]{PoulyQuartics},
\[
 F(n)=n(n+1)(n+2)(n+3),\qquad
\begin{array}{c|rrrr}
 n&2&3&5&7\\ \hline
 \sfk(F(n))&30&10&105&35 .
\end{array}
\]
Choose \(F(7)\), the largest value, as pivot. The other three kernels
multiply to \(35\) modulo squares. Put \(30\) on one side and \(10,105\)
on the other. After reduction the sides are \(30\) and \(42\), since the
two occurrences of \(5\) on the latter side cancel. Their overlaps with
\(35\), measured by greatest common divisors, are \(5\) and \(7\).
Thus the first side imposes \(5\mid F(7)\) and the other imposes
\(7\mid F(7)\). Knowing one side and the pivot determines the reduced
product on the other side.

The last observation matters when many triples give the same reduced
product. Index the rows and columns of a matrix by the two reduced
products, and enter the number of possible pivots. A row sum then counts
pivots subject to the first congruence, a column sum those subject to
the second. The geometric mean of these bounds controls the matrix on
\(\ell^2\). The squared norms of the two vectors of representation
counts are moments again. At order \(2k\) we choose groups of \(k-1\)
and \(k\) places, so that the current moment \(H_k\) occurs only in a term
of the form
\[
 N^{1/2-c}\sqrt{H_{k-1}H_k}.
\]
It can be absorbed. This explains both the reduction before taking
greatest common divisors and the need to control the sizes of the groups.

A single split need not supply two large overlaps. We move one place at
a time until the sides are interchanged. If one overlap is always small,
some step must move almost the whole pivot. After a temporary restriction
on square parts this forces two polynomial values to have a ratio of small
height. Lattice points on convex arcs control this second case. We will
remove the temporary restriction using a moment estimate that is too
costly to apply at every place, but affordable at a single exceptional one.

\subsection{Consequences for a path}

Here is the scalar conclusion for the sum just considered. Put \(S_0=0\),
let \(S(t)\) interpolate \(S_n=S_n(P)\) linearly, and set
\begin{equation}\label{eq:level}
 u_J(x)=\frac{2\log J+\tfrac12\log\log J-\tfrac12\log(4\pi)+x}
                   {\sqrt{2\log J}}\qquad(J>1).
\end{equation}
\begin{thm}\label{th:openingpaths}
Under the hypotheses of Theorem~\ref{th:opening}, almost surely the
paths \(t\mapsto S(Nt)/\sqrt{2N\LL N}\), \(0\le t\le1\), are relatively
compact in the uniform norm as \(N\to\infty\). Their limit set consists
of the absolutely continuous functions \(h\) with \(h(0)=0\) and
\(\int_0^1 |h'(t)|^2\,dt\le1\). Also, almost surely,
\[
 \liminf_{N\to\infty}\sqrt{\frac{\LL N}{N}}\max_{n\le N}|S_n|
   =\frac{\pi}{\sqrt8}.
\]
For every fixed \(x\in\R\),
\[
 \lim_{N\to\infty}\PP\left\{\max_{1\le n\le N}\frac{S_n}{\sqrt n}
                 \le u_{\log N}(x)\right\}=\exp(-e^{-x}).
\]
Replacing \(S_n\) by \(|S_n|\) in this last display changes the limit
to \(\exp(-2e^{-x})\).
\end{thm}

The two almost sure assertions need control of one and two windows at
a time. The last assertion needs simultaneous comparisons of every
fixed order. A coupling of selected windows is enough for all three.
The construction need not give a single Brownian path tracking the sums
at every scale.

The same counting method also controls how the phases of a Steinhaus
function fill the circle. Consider \(f(P(n))=\exp(2\pi i z_n)\), with
\(z_n\in[0,1)\), for a completely multiplicative function whose values
at the primes are independent and uniform on the circle. The polynomial
may now have repeated roots, provided it has at least two distinct
ones. Start after any nonpositive values. Two differences from a
single Fourier coefficient are worth pointing out. On any selected
intervals of lengths at least \(N^\delta\) in \([1,N]\), \(\delta>0\)
fixed, we can compare the counts for \emph{all} initial arcs to
increments of the same Kiefer process, up to a power of \(\log N\)
in the number of intervals. And for records of the standardized
discrepancy on initial segments,
\[
 R_n=\frac{2}{\sqrt n}\sup_{0\le t\le1}
              \left|\sum_{m\le n}(\one_{z_m<t}-t)\right|,
\]
the level giving the limit \(\exp(-2e^{-x})\) for
\(\max_{n\le N}R_n\) is
\(\sqrt{2(\LL N+\log\log\log N+x)}\).
Maximization over the arc endpoint changes the second term.
Sections~\ref{sec:emp}--\ref{sec:empmax} give the precise comparison
and the calculation of this level.

\subsection{Location among earlier results}

Klurman, Shkredov and Xu \cite[Theorem~1.1]{KSX} established Gaussian limits for
Steinhaus sums at polynomial arguments. Wang and Xu
\cite[Theorem~1.1]{WX} counted equal products at every fixed even order
with error \(O_{P,k,\eps}(N^{k-1/(6e)+\eps})\), where \(e\) is the
largest root multiplicity. For signs restricted to squarefree values,
see Chinis and Shala \cite[Theorem~1.2]{CS} and de la Bret\`eche, Wang and Xu
\cite[Theorem~1.1]{BWX}. Pylaiev \cite[Theorem~1.5 and
Remarks~1.6--1.7]{Py} gives all fixed orders for this support, including
an explicit treatment of the dependence on the order. In that
estimate the exponent saved is \(1/(40r)\) before the combinatorial
and divisor factors. The matrix of \cite[\S2]{Py} records factors
shared between individual places. Our matrix has the two reduced
group sums as indices.

For complete signs, \cite[Theorem~1.2]{BWX} already gives the central
limit theorem in Theorem~\ref{th:opening}'s range of polynomials. The
questions in \cite[pp.~3, 5]{BWX} concern the count itself, including
higher moments even for quadratics. In degree at least three,
\cite[Proposition~8.1]{BWX} bounds the number of four-element sets
by \(O_{P,\eps}(A^{11/9}N^{14/9+\eps})\) under four restrictions
\(P(n_i)/\sfk(P(n_i))\le A\) on the positive branch, for
\(1\le A\le N^5\). Theorem~\ref{th:opening} removes these restrictions
in the stated factor range. The quadratic fourth-moment bound
of \cite[Proposition~6.1]{BWX}
\(O_{P,\eps}(N^{3/2+\eps})\) and the error \(O_\eps(N^{5/3+\eps})\) in
\cite[Theorem~1.1]{PoulyQuartics} for two split quartics are stronger
than our general fourth-moment bound in those cases. We use the
square-divisor sieve in \cite[\S3]{BWX}. The treatment of fibres below
also accommodates powers of variable order.
The new counting step treats all orders in the stated range with one
fixed saving, even across several support sets and scales.

Two further distinctions concern the quantifiers. The uniform
moment sieve of \cite[Lemma~3.2]{PoulyN2} allows the random signs
to be confined to a sparse set of primes. Here all but a small
prescribed set are random. The estimate for short split products in
\cite[technical companion, Proposition~T5.1]{PoulyP1} allows the
degree to grow with the scale at fixed moment order. Here the
polynomials are fixed.

Shala \cite[Theorem~A]{Shala} obtains upper and lower bounds on the
scale \(\sqrt{N\LL N}\) for Steinhaus and squarefree-supported sums.
Here the Gaussian comparison identifies the limit set and constants,
and also treats complete signs. The target laws are the classical laws
of Strassen, Chung, and Darling and Erd\H{o}s
\cite{Strassen,Chung,Darling}. We give the arguments needed to transfer
them, including a proof of the extreme-value calculation.

Section~\ref{sec:setup} states the comparison with its uniformities.
Sections~\ref{sec:arith}--\ref{sec:mom} prove the count.
Section~\ref{sec:responses} treats bounded functions of Haar variables,
including discontinuous functions, by counting possible integer
lattices of valuations. Section~\ref{sec:couple} converts the estimates
to a comparison of paths.
Sections~\ref{sec:lil} and~\ref{sec:records} treat the three limit laws.
Section~\ref{sec:boundary} keeps the earlier sum in its own law when
the two scales are very far apart. This gives an integral test for
crossings of moving boundaries.
Section~\ref{sec:affine} returns to the quartics, where an affine
identity forces an overlap. Section~\ref{sec:emp} studies the empirical
distribution of Steinhaus angles, where a single exceptional-list
bound controls all intervals of a partition.
Section~\ref{sec:empmax} determines its large and small fluctuations.
Appendix~\ref{sec:sieve} discusses the square-divisor input on
short intervals and beyond cubic factors.

%% file: setup.tex
\section{The comparison and its uniformities}\label{sec:setup}

\subsection{Which observations are compared?}

Fix a finite family \(\calP\) of integer polynomials with positive leading
coefficients. Each has at least two distinct complex roots. For the first
part of the argument assume
\begin{equation}\label{eq:noaff}
 P(X)\ne cQ(aX+b)\quad
 (P\ne Q\text{ in }\calP,\ a,c\in\Q_{>0},\ b\in\Q).
\end{equation}
This excludes a systematic coincidence of labels. We explain how to
deal with such coincidences in Section~\ref{sec:affine}. We call
\(\alpha=(P,n)\), \(n\ge1\), \(P(n)\ne0\), a label. Write
\(m_\alpha=|P(n)|\). A zero of \(P\) contributes nothing. Terms with
negative values can always be omitted by a weight.

We work in one of the following models at a time. The prime variables
are shared by the whole family.
\begin{itemize}
\item In model \(\sgnE\) they are independent fair signs, extended
completely multiplicatively. All polynomials are separable. For
initial segments assume
\begin{equation*}\tag{H}\label{eq:H}
 \#\{1\le n\le M:\ \exists b>\sqrt M,\ b\in\N,\ b^2\mid P(n)\}
       \ll M^{1-\alpha_0}
\end{equation*}
for some \(\alpha_0>0\). By \cite[Definition~3.5 and
Proposition~3.6]{BWX}, any \(\alpha_0<1/13\) works if each irreducible
factor has degree at most three.
\item In model \(\sgnR\) take the same kind of signs and keep only
labels with \(m_\alpha\) squarefree. All polynomials are separable.
We require no sieve estimate.
\item In model \(\ste\) use independent uniform points of
\(\T=\{z\in\C:|z|=1\}\) at the primes and extend completely
multiplicatively. Roots may have multiplicities.
\end{itemize}
The word \emph{active} means that the label is retained. For now
write \(f\) for the underlying completely multiplicative function.
An active observation \(Y_\alpha\) is \(f(m_\alpha)\) for signs and
\[
  \sqrt2\big(\Re f(m_\alpha),\Im f(m_\alpha)\big)\trp
\]
for the circle. An inactive observation is zero. Let \(d_0=1\) or \(2\)
be the corresponding dimension. The independent model \(Y_\alpha^*\)
uses fresh independent signs or uniform phases at each active
\emph{label}. The Gaussian model \(Z_\alpha\) uses independent
\(N(0,I_{d_0})\) vectors there. Both comparison models keep every zero.

Fix \(B\ge1\) and let \(X\) tend to infinity. We may prescribe arbitrary
values of the prime variables at primes in a deterministic set \(\calS\).
All other prime variables keep their product law. In particular, a
prescribed circle value is interpreted by this construction even when
the conditioning event would have probability zero. For model \(\sgnR\)
we allow the more general rule of keeping any deterministic subset on
which \(v_p(m_\alpha)\le1\) for \(p\notin\calS\). This permits clearing
fixed denominators later. In the other models arbitrary deletions can
be made by weights.

\subsection{Which intervals are allowed?}

An argument interval is \(J=(b,b+M]\), with integer \(b\ge0\),
\(X\le M\le X^B\), \(b+M\le X^B\). For \(\sgnR,\ste\) all such
intervals are allowed. For \(\sgnE\) require \eqref{eq:H} on the
particular intervals being used, in the form
\begin{equation*}\tag{\(\mathrm H_J\)}\label{eq:localH}
    \#\{n\in J\cap\Z:\ \exists l>\sqrt M,\ l\in\N,\ l^2\mid P(n)\}
                \ll M^{1-\alpha_0}
\end{equation*}
with the same constants on these intervals. For \(b=0\) this is
\eqref{eq:H}. No condition on other intervals is needed for the
comparison. For instance, for \(\ste\) we can take lengths \(N^\delta\)
anywhere in \([1,N]\), with any fixed \(0<\delta<1\), by using
\(X=N^\delta\) and \(B=1/\delta\).
Section~\ref{sec:sieve} gives short-interval criteria for \(\sgnE\).

\subsection{The relation estimate}

For signs, the ordinary test for a square uses the parity of the
valuations at each prime. It costs little to make a more flexible test
under the same polynomial assumptions. This flexibility will let us
treat discontinuous functions of the observations in
Section~\ref{sec:responses}.

Let \(\Gamma\) be a finitely generated abelian group, written additively,
and assign slot \(i\) a nonzero coefficient \(g_i\in\Gamma\).
For a label \(\alpha\) set
\[
 b_\alpha(g)=(v_p(m_\alpha)g)_{p\notin\calS}
      \in G=\bigoplus_{p\notin\calS}\Gamma .
\]
For \(\sgnE,\sgnR\) we allow every such \(\Gamma\) and coefficients.
For \(\ste\) take \(\Gamma=\Z\) and \(g_i=\pm1\) at first.
A list of labels is \emph{matched} if the sum of coefficients
at each individual label is zero in \(\Gamma\). A matched list satisfies
\begin{equation}\label{eq:relation}
                   \sum_i b_{\alpha_i}(g_i)=0 .
\end{equation}
The converse may fail. For the original signs use
\(\Gamma=\F_2\), \(g_i=1\). On the circle the minus signs specify
conjugations. In either case orthogonality at the unprescribed primes
means that \eqref{eq:relation} is precisely the test for a product to
have nonzero expectation. Its expectation then has modulus one, with a
possible phase from \(\calS\).

\begin{thm}[Uniform relation bound]\label{th:rel}
There exist \(c,\lambda,\kappa>0\), with \(\lambda,\kappa<1/4\), such
that the following holds for all sufficiently large \(X\). Suppose
\[
 |\calS|\le(\log X)^{1+\kappa},\qquad 1\le r\le(\log X)^\kappa .
\]
For \(1\le i\le r\), take \(P_i\in\calP\), an allowed interval
\(J_i\) of length \(M_i\),
\(M_iX^{-\lambda}\le L_i\le M_i\) and any set \(A_i\) of at most
\(L_i\) active arguments in \(J_i\) for \(P_i\). For any allowed coefficients,
\begin{equation}\label{eq:rel}
  \#\{(n_i)\in\textstyle\prod_i A_i:
    \eqref{eq:relation}\text{ holds for }\alpha_i=(P_i,n_i)
       \text{ and the list is unmatched}\}
   \ll X^{-c}\prod_i\sqrt{L_i}.
\end{equation}
\end{thm}

Constants in this theorem may depend on the fixed family, \(B\), the
model and the constants in \eqref{eq:localH} where used. They are uniform
in the order, the supports, the prescribed primes and their values,
and the allowed groups and coefficients.
Throughout, \(M_i,L_i\) may be real. Integer endpoints are rounded
down in counting sets.

\begin{cor}[Mixed moments]\label{cor:mixed}
For each \(i\) and \(P\in\calP\), let \(w_{i,P,n}\in\R^{d_0}\) have
norm bounded by a fixed constant and be supported on at most \(L_i\)
arguments in \(J_i\), allowed for the polynomial concerned. Put
\[
   U_i(Y)=L_i^{-1/2}\sum_{P\in\calP}\sum_n w_{i,P,n}\trp Y_{P,n}.
\]
Under the preceding conditions, for either \(D=Y^*\) or \(D=Z\),
\begin{equation}\label{eq:moment}
 \left|\EE\prod_{i=1}^r U_i(Y)-\EE\prod_{i=1}^r U_i(D)\right|
    \ll X^{-c},
\end{equation}
possibly with a smaller \(c>0\). The implicit constant may also depend
on the weight bound.
\end{cor}

There is no lower bound on the actual cardinality of a support.
\(L_i\) specifies the normalization at which the error is small.
The first assertion of Theorem~\ref{th:opening} follows from
Theorem~\ref{th:rel} with \(X=M_i=L_i=N\), \(\calS=\varnothing\).
Replacing nonzero values by their absolute values includes every
list being counted. In the second assertion the Gaussian variance is
\(1+O_P(1/N)\), since only finitely many \(P(n)\) are nonpositive.
Replacing it by one costs \(N^{-1+o(1)}\), by the Gaussian moment
formula and \(r\log(2r)=o(\log N)\).

\subsection{A coupling on selected windows}

For a deterministic sequence of matrices \(A_{P,n}\) of size
\(d_1\times d_0\) and uniformly bounded operator norm, write
\[
  S_n(Y)=\sum_{m\le n}\sum_{P\in\calP} A_{P,m}Y_{P,m},\qquad
  G_n=S_n(Z).
\]
Here and below the sum over labels omits roots. Extend both processes
linearly between integers. A window consists of integers \(b\ge0\),
\(H\ge1\), an allowed interval \(J\) of length \(M\) for the
polynomials used, and such a weight sequence. Its path is
\begin{equation}\label{eq:window}
   W(Y,t)=\frac{S_{b+Ht}(Y)-S_b(Y)}{\sqrt H},\qquad 0\le t\le1.
\end{equation}

\begin{thm}[Selected windows]\label{th:couple}
Fix \(d_1\) and the uniform weight bound. With \(\lambda,\kappa\)
as in Theorem~\ref{th:rel}, reduced if necessary, there exists \(a>0\)
such that the following holds. Select at most \((\log X)^a\) windows,
each with its own weights and
\[
 (b,b+H]\subseteq J,\qquad H\ge M X^{-\lambda/2}.
\]
For any prescription on \(\calS\) as in Theorem~\ref{th:rel}, one
can couple \(Y\) to a single collection of the Gaussian labels \(Z\)
so that
\begin{equation}\label{eq:couple}
 \PP\left(\max_{\text{selected windows}}\sup_{0\le t\le1}
       |W(Y,t)-W(Z,t)|>(\log X)^{-a}\right)
   \le \exp\big(-(\log X)^a\big).
\end{equation}
The windows and weights are chosen before the remaining prime variables
are drawn. The coupling can depend on all these choices and on \(X\).
\end{thm}

For instance, take any one real endpoint in this theorem and suppose
its Gaussian variance \(\sigma_X^2\) stays bounded away from zero.
Uniformly for \(0\le z\le(\log X)^{a/3}\),
\begin{equation}\label{eq:moderate}
 \PP\{W(Y,1)>\sigma_X z\}=(1+o(1))\overline\Phi(z),
\end{equation}
where \(\overline\Phi(z)=\PP\{N(0,1)>z\}\).
Indeed a change of size \(O((\log X)^{-a})\) in \(z\) costs a relative
\(o(1)\) by the normal tail estimate, and the exceptional probability
in \eqref{eq:couple} is smaller than the tail throughout this range.

%% file: arithmetic.tex
\section{The cost of one exceptional place}\label{sec:arith}

For \(b\in G\) put
\[
  W(b)=\prod_{p\notin\calS}p^{\nu(b_p)},\qquad
  \nu(z)=
  \begin{cases}
     \one_{z\ne0}&\text{in the tests for }\sgnE,\sgnR,\\
     |z|&\text{in the test for }\ste .
  \end{cases}
\]
Both choices give \(W(-b)=W(b)\) and \(W(b+b')\mid W(b)W(b')\).
Write \(q_\alpha(g)=W(b_\alpha(g))\), or simply \(q_\alpha\)
for a fixed slot. In the binary case this is the squarefree core
outside \(\calS\). In the general group case a prime dividing
\(m_\alpha\) exactly once still contributes to \(q_\alpha\) for every
nonzero \(g\).

Let \(D\) bound the degrees and fix \(C>BD+2\), so that
\(m_\alpha\le X^C\) in all our ranges for large \(X\).
The symbols \(d,e\) refer to the degree and largest root multiplicity
of a particular polynomial. In particular \(d\ge e+1\).
We use \(\omega(h)\) for the number of distinct prime divisors.
By \cite[Lemma~2.1 and proof of Proposition~2.2]{WX}, for any
interval \(J\) of length \(M\ge1\),
\begin{equation}\label{eq:crt}
 \#\{n\in J\cap\Z:h\mid P(n)\}
   \ll_P d^{\omega(h)}(1+M/h^{1/e})\qquad(h\in\N).
\end{equation}
Indeed take a fixed separable \(Q\in\Z[X]\) with \(Q\mid P\mid Q^e\),
retaining the content of \(P\) and one copy of each primitive factor.
If \(h\mid Q(n)^e\), then
\(\ell=\prod_{p\mid h}p^{\lceil v_p(h)/e\rceil}\) divides \(Q(n)\).
Huxley's root-class bound as quoted there gives
\(O_Q(d^{\omega(h)})\) classes modulo \(\ell\).
Each occurs at most \(1+M/\ell\le1+M/h^{1/e}\) times, irrespective
of the left endpoint. We have \(\omega(h)\ll_C\log X/\log\log X\) for
\(h\le X^C\), since \(h\ge\omega(h)!\).

\subsection{Divisors of limited size}

An energy of order \(2k\) will involve products as large as \(X^{Ck}\).
Counting \emph{all} their divisors can lose the saving sought in
\eqref{eq:rel}. Only divisors of size at most \(X^C\) are needed to
test a single new value.

\begin{lem}\label{lem:rankin}
For every fixed \(\rho>0\) and fixed \(C_1>0\), if \(\kappa>0\) is
sufficiently small, any set of at most
\(C_1(\log X)^{1+\kappa}\) primes supports at most \(X^\rho\) positive
integers up to \(X^C\). In particular this bounds the number of divisors
of size at most \(X^C\) of any \(w\) with
\(\log w\le C_1(\log X)^{1+\kappa}\), on increasing \(C_1\) by an
absolute factor.
\end{lem}
\begin{proof}
Choose \(0<s<1\) with \(Cs<\rho/2\). For \(l\) primes the count is
bounded by
\[
  X^{Cs}\prod_p (1-p^{-s})^{-1}
  \le X^{Cs}\exp\big(O_s(1+l^{1-s})\big).
\]
Here the \(j\)-th smallest prime is at least \(j+1\). Choose
\((1+\kappa)(1-s)<1\). For the second assertion use
\(\omega(w)\le(\log w)/\log2\).
\end{proof}

All subsequent requirements that \(\kappa\) be sufficiently small are
finite in number. We choose it after the fixed powers of \(X\) have
been specified. In particular, writing \(K_0=(\log X)^\kappa\), any
factor of the form \((C_2 K_0)^{O(K_0)}\) is \(X^{o(1)}\).

\subsection{A temporary restriction}

The parameter \(\theta\) must be small enough for the height loss
in counting pairs. The discarded proportion will be \(O(X^{-\beta})\).
We allow a smaller loss \(X^\lambda\) when normalizing sparse supports
and reserve \(X^\eta\) for individual divisor and norm bounds. Fix
\[
 \theta=\tfrac1{40},\quad
 \beta=\min\{\theta/(8D),\alpha_0/2\},\quad
 \lambda=\beta/8,\quad \eta=\lambda/100 ,
\]
using \(\alpha_0=1\) when \eqref{eq:H} is not needed. To keep the definition of a good label independent of \(g\), put
\[
  q_\alpha^{\min}=
   \begin{cases}
    \prod_{p\notin\calS,\ p\parallel m_\alpha}p&(\sgnE,\sgnR),\\
    \prod_{p\notin\calS}p^{v_p(m_\alpha)}&(\ste).
   \end{cases}
\]
Thus \(q_\alpha^{\min}\le q_\alpha\) for every allowed coefficient.
A label in an interval of length \(M\) is \emph{good} if
\begin{equation}\label{eq:good}
 n\ge M X^{-\theta/D},\qquad m_\alpha/q_\alpha^{\min}\le X^\theta .
\end{equation}
Goodness can depend on the slot. For large \(X\), all good arguments
are on positive, strictly increasing branches. The leading term of
\(P\) gives
\begin{equation}\label{eq:qsize}
 q_\alpha\ge M^d X^{-3\theta}\ge M^e X^{1-3\theta}.
\end{equation}

\begin{lem}\label{lem:bad}
For each polynomial and allowed interval of length \(M\) there are \(O(MX^{-\beta})\)
active arguments failing \eqref{eq:good}.
\end{lem}
\begin{proof}
The first restriction costs at most \(MX^{-\theta/D}\).
The part of \(m_\alpha\) supported on \(\calS\) exceeds \(X^{\theta/4}\)
for at most
\[
 \ll X^{\eta+o(1)}(1+M X^{-\theta/(4e)})
\]
arguments, by Lemma~\ref{lem:rankin} and \eqref{eq:crt}. For
\(\sgnR,\ste\) this suffices. For \(\sgnE\), also discard labels for
which \(b^2\mid m_\alpha\) with \(b>X^{\theta/4}\).
The range \(b>\sqrt M\) costs \(O(M^{1-\alpha_0})\) by \eqref{eq:localH}.
For the rest, \eqref{eq:crt} with \(e=1\), summed over the moduli
\(b^2\), costs
\[
 \ll X^{o(1)}(\sqrt M+M X^{-\theta/4}).
\]
If \(a\ge2\) then \(a\le3\lfloor a/2\rfloor\). Hence on the
remaining labels the product of all powers \(p^a\parallel m_\alpha\)
with \(a\ge2\) is at most \(X^{3\theta/4}\). Together with the
\(\calS\)-part this proves \eqref{eq:good}.
\end{proof}

\subsection{A fibre bound uniform in the order}

A coefficient \(g\) of order \(l\) records valuations modulo \(l\).
The following elementary gap argument gives the modest fibre bound
we need. For \(l=2\), see also \cite[Lemmas~3.2--3.3]{BWX}, whose
estimate in degree at least three has no logarithmic dependence
on the argument bound.

\begin{lem}\label{lem:fibre}
For fixed separable \(P\) of degree \(d\ge2\), uniformly in integers
\(l\ge2\) and \(w\ne0\),
\[
 \#\{1\le n\le M:P(n)=w y^l\ne0\text{ for some }y\in\Z\}
            \ll_{P,\eps} M^\eps
\]
for each \(\eps>0\).
\end{lem}
\begin{proof}
For large \(l\) the bound \(|y|\ll_P M^{d/l}\) suffices, since
each \(y\) gives at most \(d\) arguments. Thus we may fix \(l\).
We prove a bound \(O_{P,l}(C_{P,l}^{\omega(|w|)}\log(2M))\).
It suffices since \(|w|\ll_P M^d\) if the fibre is nonempty.

Let \(c>0\) be the leading coefficient, \(K\) a splitting field,
\(\alpha_1,\ldots,\alpha_d\) the distinct roots, and
\(L_i(n)=c(n-\alpha_i)\). These are algebraic integers with product
\(c^{d-1}P(n)\). Outside the prime ideals dividing \(cw\) or any
fixed \(c(\alpha_i-\alpha_j)\), \(i\ne j\), at most one factor can
have positive valuation and that valuation is a multiple of \(l\).
We use unique factorization of ideals, finiteness of the ideal class
group and finite generation of the unit group
\cite[Theorems~3.7, 4.4 and 5.1]{Milne}.

For \(i=1,2\), write \((L_i)=\mathfrak a_i\mathfrak b_i^l\) with
integral ideals, taking the valuations of \(\mathfrak a_i\) in
\(\{0,\ldots,l-1\}\). There are
\(\exp(O_{P,l}(1+\omega(|w|)))\) choices for this pair of remainders.
Choose an integral ideal \(\mathfrak t_i\) from a fixed finite set
with \(\mathfrak b_i\mathfrak t_i=(u_i)\) principal. Write
\[
         L_i(n)=A_i u_i(n)^l,\qquad
         (A_i)=\mathfrak a_i\mathfrak t_i^{-l}.
\]
Here \(u_i(n)\) is integral. For fixed ideals one can choose \(A_i\)
from a finite list of bounded size by absorbing \(l\)-th powers of
units into \(u_i\). Also
\(|N_{K/\Q}(A_i)|\ge N(\mathfrak t_i)^{-l}\).

Fix \(A_1,A_2\) and \(Y\le n\le2Y\), with \(Y\) sufficiently large.
For each embedding \(\sigma:K\to\C\) choose a fixed \(l\)-th root of
\(\sigma(A_1/A_2)\). Its product with \(\sigma(u_1(n)/u_2(n))\)
is an \(l\)-th root of
\[
                  \frac{n-\sigma(\alpha_1)}{n-\sigma(\alpha_2)} .
\]
This quotient lies near one. Separate the arguments according to
the analytic branch of the root at one in each embedding. There are
at most \(l^{[K:\Q]}\) choices. Within a class the root changes by
\(O_{P,l}(|n-m|/Y^2)\), by differentiation on \([Y,2Y]\).
Consequently the algebraic integer
\[
         \Delta=u_1(n)u_2(m)-u_1(m)u_2(n)
\]
satisfies
\[
  |\sigma(\Delta)|\ll_{P,l}
        |\sigma(A_1A_2)|^{-1/l}Y^{2/l}\frac{|n-m|}{Y^2}.
\]
Indeed \(|\sigma(u_2(n))|\ll_P(Y/|\sigma(A_2)|)^{1/l}\).
Multiply over the embeddings. Since \(2/l\le1\), if
\(|n-m|\le \delta Y\) with \(\delta>0\) sufficiently small depending
only on \(P,l\), the absolute norm of \(\Delta\) is less than one.
It follows that \(\Delta=0\). Raising the ratio equality to the
\(l\)-th power then gives \(n=m\) since \(\alpha_1\ne\alpha_2\).
A bounded subdivision of each dyadic interval suffices, giving the
claimed bound.
\end{proof}

\subsection{A rough norm on an arbitrary subset}

Choose independently at each unprescribed prime a Haar character of
\(\Gamma\), meaning a uniform element of the compact dual group.
Equivalently, decompose \(\Gamma\) into copies of \(\Z\) and finite
cyclic groups and use independent uniform phases and roots of unity.
Write \(\chi(b)\) for the product of the evaluations at \(b_p\).
Then \(\EE\chi(b)\overline{\chi(b')}=\one_{b=b'}\). These auxiliary
variables serve to count relations, regardless of the observation
being studied.

\begin{lem}\label{lem:rough}
Given \(\rho>0\), for \(\kappa\) sufficiently small, any set \(A\)
of active arguments for one polynomial and any \(|c_n|\le1\) satisfy
\begin{equation}\label{eq:rough}
 \left\|\sum_{n\in A} c_n\chi(b_{P,n}(g))\right\|_{2k}
     \le X^\rho\sqrt{|A|}\qquad(1\le k\le 4K_0,\ k\in\N).
\end{equation}
This holds for every fixed nonzero \(g\) in a sum, with a uniform
constant. For \(\ste\) the rough bound allows any nonzero integer \(g\).
\end{lem}

\begin{proof}
First, each vector \(b_{P,n}(g)\) comes from at most \(X^{\rho/2}\)
arguments. For \(\sgnE\) and \(g\) of finite order \(l\), the vector
determines the residues of the valuations outside \(\calS\) modulo
\(l\). Restoring the part on \(\calS\) costs at most \(X^{\rho/4}\)
possibilities by Lemma~\ref{lem:rankin}. With all residues known,
\(m_\alpha=w y^l\) for a fixed \(l\)-th-power-free \(w\).
Apply Lemma~\ref{lem:fibre} with a sufficiently small exponent since
the right endpoint is at most \(X^B\), allowing both signs of \(P(n)\). For infinite order,
or in \(\sgnR\) with any nonzero coefficient, each unprescribed
valuation itself is determined. After restoring the part on \(\calS\),
a value has at most \(2D\) preimages.

Here is a norm estimate that does not depend on the order of \(g\).
At one prime let \(z\) be the random evaluation at \(g\), uniform on
a circle or on the \(l\)-th roots of unity. Write a character sum as
\(A_0+\sum_{a\ge1}A_a z^a\), with the coefficients depending only on
other primes and \(a<l\) for finite order, grouping residues first.
For a fresh copy \(z'\) put \(D'=\sum_{a\ge1}A_a(z^a-(z')^a)\).
Jensen's inequality in \(z'\) and symmetry of \(D'\) conditional
on the other primes give, with a fresh fair sign \(\epsilon\),
\begin{align}
 \left\|A_0+\sum_{a\ge1} A_a z^a\right\|_{2k}^2
   &\le \|A_0+\epsilon D'\|_{2k}^2
     \le \|A_0\|_{2k}^2+(2k-1)\|D'\|_{2k}^2 \notag\\
   &\le \|A_0\|_{2k}^2+C_2 k\sum_{a\ge1}a^2\|A_a\|_{2k}^2 .
      \label{eq:bonami}
\end{align}
For the middle inequality the average of \(|z_1\pm z_2|^{2k}\) is
maximal for fixed moduli when \(z_1,z_2\) are collinear. It is then at
most \((|z_1|^2+(2k-1)|z_2|^2)^k\) by the binomial theorem, since
\(\binom{2k}{2j}/\binom{k}{j}
=\prod_{i=0}^{j-1}(2k-2i-1)/(2i+1)\). Take the \(L^k\) triangle
inequality. For the last line use \(\|D'\|_{2k}\le2\sum_a\|A_a\|_{2k}\)
and \(\sum_{a\ge1}a^{-2}<\infty\).

Iterating \eqref{eq:bonami} gives a sum of squares of the grouped
coefficients weighted, for each representing \(m_\alpha\), by at most
\[
   (C_2 k)^{\omega(m_\alpha)}\tau(m_\alpha)^2
            \le X^{O_C(\kappa)+o(1)},
\]
since every exponent used is at most the original valuation.
Here \(\tau(m)=m^{o(1)}\) follows, for any fixed \(\eps>0\), by
bounding \(a+1\le p^{a\eps}\) for \(p\ge2^{1/\eps}\) and absorbing
the bounded suprema of \((a+1)p^{-a\eps}\) at the remaining primes.
By Cauchy--Schwarz on the fibres the unweighted sum of squares is at
most \(X^{\rho/2}|A|\). Taking \(\kappa\) small proves the claim.
\end{proof}

We use Lemma~\ref{lem:rough} with \(\rho=\eta\). For a set of discarded
arguments its price, relative to \(\sqrt L\), is at most
\begin{equation}\label{eq:badgain}
        O\big(X^{\eta-(\beta-\lambda)/2}\big).
\end{equation}
Multiplying \(r-1\) further costs \(X^\eta\) would destroy this
saving. The next two sections obtain bounds on the other places with
only polynomial growth in \(r\).

%% file: cut.tex
\section{Splitting a relation at a largest value}\label{sec:cut}

Consider a solution of \eqref{eq:relation} on good arguments.
Write \(b_i=b_{\alpha_i}(g_i)\), \(m_i=m_{\alpha_i}\) and
\(q_i=W(b_i)\). Choose a pivot \(*\) with \(m_*\) maximal, set
\(q=q_*\), \(T=X^\theta\), and define
\[
             D_q(u)=\gcd(q,W(u)).
\]
For a subset of the other slots, denote the sum of its \(b_i\) by
\(u\), and that of the complement among those slots by \(v\).
The identity \(u+v=-b_*\) implies
\begin{equation}\label{eq:cover}
 D_q(u)D_q(v)\ge q,\qquad
 D_q(u\pm b_j)\le D_q(u)\gcd(q,q_j).
\end{equation}
Indeed, prime by prime the exponent in \(D_q\) is the coordinate
weight exponent truncated at \(v_p(q)\), and truncation preserves
subadditivity. Applying the second bound to the reverse step gives
the same control in both directions.

\begin{lem}[Two central sizes]\label{lem:cut}
Let \(l=\lfloor(r-1)/2\rfloor\). At least one of the following holds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Some subset of the other slots has size \(l\) or \(l+1\)
and satisfies \(D_q(u),D_q(v)\ge T\).
\item There is another slot \(j\) such that
\(\gcd(m_*,m_j)>m_* X^{-3\theta}\).
\end{enumerate}
\end{lem}
\begin{proof}
Begin with \(l\) slots. Add one of the original complementary slots,
then remove one of the original slots, and continue until the initial
set is replaced by its complement. The size stays at \(l\) or \(l+1\).
If (i) fails, exactly one of the two overlaps is less than \(T\),
since \(q>T^2\) by \eqref{eq:qsize}. The other exceeds \(q/T\).
At the endpoints the smaller side is reversed. At some step, therefore,
one overlap changes by a factor exceeding \(q/T^2\). The second
inequality of \eqref{eq:cover} gives
\[
 \gcd(m_*,m_j)\ge\gcd(q,q_j)>q/T^2\ge m_* X^{-3\theta}.
\]
\end{proof}

For \(r=2k\) the two sizes in (i) are \(k-1,k\) in some order.
For \(r=2k+1\) the complement can have size \(k-1\).
Only the even case will be used to close an induction.

\subsection{The cost of a small rational ratio}

\begin{lem}\label{lem:curve}
For distinct good labels in intervals of lengths \(M,N\), the number of ordered
pairs satisfying (ii), with the first value at least the second, is
\[
   \ll X^{6\theta}(MN)^{1/3}\le \sqrt{MN}\,X^{-1/3+6\theta}
\]
up to a constant depending on the family.
\end{lem}
\begin{proof}
Since the pivot is largest, the reduced numerator and denominator of
the ratio are both at most \(X^{3\theta}\). Fix one ratio \(c\).
On the increasing branches the equation \(P(x)=cQ(y)\) is a smooth
increasing graph in the rectangle in question, possibly empty.
An affine graph containing two lattice points has positive rational
slope and rational intercept. This contradicts \eqref{eq:noaff}
for different polynomials. For \(P=Q\) the affine map permutes a finite
root set containing at least two points. An iterate fixes those points,
so that iterate is the identity. A positive real slope then forces the
original map to be the identity, which gives the same label.

For a nonaffine graph the number of zeros of \(y''\) is \(O_D(1)\).
Here are details ensuring uniformity in \(c\). On the graph the
partial derivative in \(y\) of \(P(x)-cQ(y)\) is nonzero. Hence the
connected graph lies on one irreducible component over \(\C\).
Implicit differentiation shows that the numerator of \(y''\) is a
polynomial of bounded degree, up to a nonzero constant. It cannot
vanish identically on this component, since the graph would be affine.
B\'ezout's bound now gives the assertion.

We use the distinct directions of lattice segments as in the
classical convex-curve problem of Jarn\'ik \cite[\S1]{Jarnik}.
Here we give the version for unequal side lengths.
On any resulting strictly convex or concave arc let \(h\) consecutive
segments join the lattice points in increasing order. Their slopes are
distinct and both coordinate increments are positive integers. If
\(h>0\), at least half the segments have increments at most \(4M/h\)
and \(4N/h\), respectively, since the sums of the increments are at
most \(M,N\). Thus \(h/2\le16MN/h^2\). Including endpoints costs
\(O_D(1)\) more points. Summing over the ratios proves the claim.
\end{proof}

\subsection{A matrix of possible pivots}

Fix the pivot slot with interval length \(M\), normalization \(L\) and polynomial
\(P\). Fix the two groups \(I,J\) of the other slots. We retain only
the two overlap conditions of Lemma~\ref{lem:cut}(i) and the original
single-slot support conditions. In particular we may drop the
maximality of the pivot and any distinctness requirements. This
enlargement makes the representation counts on the two sides separate.

Take dyadic bins \([d_1,2d_1),[d_2,2d_2)\) for \(D_q(u),D_q(v)\).
Use \(d_P=\deg P\) and \(e\) for the largest root multiplicity.
For any nonempty pair of bins we have
\begin{equation}\label{eq:dyad}
 d_1,d_2\ge T/2,\qquad
 4d_1d_2\ge M^{d_P}X^{-3\theta}\ge M^e X^{1-3\theta}.
\end{equation}
Let \(K(u,v)\) count the good pivot arguments in the given support
such that \(u+v=-b_*\) and both bin conditions hold. The indices
\(u,v\) range over possible sums for \(I,J\), hence form finite sets.
The pivot quantity \(q\) varies inside this count.

\begin{lem}\label{lem:schur}
The matrix satisfies
\[
                 \|K\|_{\ell^2\to\ell^2}\ll \sqrt L\,X^{-\gamma},
       \qquad \gamma=\theta/(4D).
\]
\end{lem}
\begin{proof}
Fix \(u\). Each pivot argument determines \(v\), and
\(D_q(u)\) is a divisor of \(W(u)\) of size at most \(X^C\).
Since the support of \(u\) is contained in the union of the prime
supports of the values on that side, it has at most \(Cr\log X/\log 2\)
elements. Lemma~\ref{lem:rankin} permits at
most \(X^{\eta/2}\) such divisors, also when the number of slots is
at most \(4K_0\). Each divides \(P(n_*)\). By \eqref{eq:crt}, the row
and, symmetrically, column sums are bounded respectively by
\[
      R\ll X^\eta(1+M d_1^{-1/e}),\qquad
      C'\ll X^\eta(1+M d_2^{-1/e}).
\]
Using \eqref{eq:dyad} we get
\begin{align*}
 RC'&\ll X^{2\eta}
  \left(1+M X^{-\theta/e}+M X^{-(1-3\theta)/e}\right)\\
    &\ll L X^{2\eta+\lambda-\theta/D}\ll L X^{-2\gamma}.
\end{align*}
Cauchy--Schwarz with weights \(K(u,v)\) gives
\begin{equation}\label{eq:schur}
  \left|\sum_{u,v} K(u,v)A(u)B(v)\right|^2
  \le RC'\sum_u |A(u)|^2\sum_v|B(v)|^2
\end{equation}
for any two vectors. This proves the bound.
\end{proof}

For \(I\) let \(A_I(u)\) count the ways to achieve the sum \(u\)
on its slots, with all coefficients one. Write
\(F_i=\sum_{n\in A_i^{\rm good}}\chi(b_{P_i,n}(g_i))\).
Orthogonality gives
\begin{equation}\label{eq:energy}
 \sum_u A_I(u)^2
    =\left\|\prod_{i\in I}F_i\right\|_2^2.
\end{equation}
The empty product is one. Equations \eqref{eq:schur} and
\eqref{eq:energy} bound the number of relations in these bins by
\begin{equation}\label{eq:assembly}
 \ll \sqrt L\,X^{-\gamma}
    \left\|\prod_{i\in I} F_i\right\|_2
    \left\|\prod_{i\in J} F_i\right\|_2 .
\end{equation}
This is the promised use of both congruences. There are only
\(O(r2^r(\log X)^2)=X^{o(1)}\) choices of pivot, groups and bins.
The saving in \eqref{eq:assembly} does not depend on either group size.

%% file: moments-proof.tex
\section{Closing the moment estimate}\label{sec:mom}

\subsection{One support}

Fix one polynomial, a nonzero coefficient \(g\) and any subset \(A\) of good arguments with
\(|A|\le L\). Put
\[
           F=\sum_{n\in A}\chi(b_{P,n}(g)),\qquad
           H_k=\EE |F|^{2k},\qquad H_0=1 .
\]
We first control these quantities with coefficients one, so every
count in the expansion is nonnegative.

\begin{prop}\label{prop:sharp}
Uniformly for \(1\le k\le 2K_0\),
\begin{equation}\label{eq:sharp}
           H_k\le(C_3 k^2)^k L^k .
\end{equation}
\end{prop}
\begin{proof}
Expand \(F^k\overline F^k\). If two equal labels cancel in the group,
choosing their places and their common index costs at most
\(O(k^2)L H_{k-1}\), including the other slots. For a same-orientation pair that does not cancel we have \(2g\ne0\).
For fixed places, H\"older and Lemma~\ref{lem:rough} give
\begin{equation}\label{eq:double}
 \left\|\sum_{n\in A}\chi(b_{P,n}(2g))\right\|_k
               \|F\|_{2k}^{2k-2}
     \le X^\eta\sqrt L\, H_k^{\,1-1/k}
\end{equation}
as an upper bound for its contribution. Such a pair requires \(k\ge2\).
No invariance of the prime distribution under squaring is needed.

For distinct labels use Lemma~\ref{lem:cut}. In case (ii) the possible
pairs for fixed places number
\(O(L X^{-1/3+6\theta+\lambda})\) by Lemma~\ref{lem:curve}.
After the pair is fixed the remaining slots have a prescribed sum in
\(G\). Their count is a Fourier coefficient of a product of \(2k-2\)
copies of \(F,\overline F\), bounded by \(H_{k-1}\) irrespective of
the orientations. In case (i) the product norms in
\eqref{eq:assembly} are exactly \(\sqrt{H_{k-1}}\) and \(\sqrt{H_k}\).
Including all choices gives, for some \(\gamma_1>0\),
\begin{equation}\label{eq:rec}
 H_k\le C_4 k^2 L H_{k-1}+C_4 k^2 X^\eta\sqrt L\,H_k^{\,1-1/k}
           +X^{-\gamma_1}\sqrt{L H_{k-1}H_k}.
\end{equation}
The constant can be fixed uniformly up to the stated order, since the
choice factors multiplying a power saving are \(X^{o(1)}\).

If \(H_k<L^k\) there is nothing to prove at this step. Otherwise
\(C_4 k^2 X^\eta\sqrt L\,H_k^{-1/k}\le C_4 k^2 X^\eta/\sqrt L\le1/4\) for large \(X\).
The last term in \eqref{eq:rec} is at most
\(H_k/4+X^{-2\gamma_1}L H_{k-1}\). Thus either \(H_k<L^k\) or
\(H_k\le C_5 k^2 L H_{k-1}\). Induction proves \eqref{eq:sharp}.
\end{proof}

The expansion of an even absolute moment with coefficients of modulus
at most one is bounded by the same count, by taking absolute values
after prime orthogonality. Consequently for \(1\le s\le 2K_0\),
on rounding up to an even order, any good sum of this kind has
\(L^s\) norm \(\ll(s+1)\sqrt L\). For any support of size at most \(L\)
the same conclusion holds by \eqref{eq:badgain} and the triangle
inequality. In particular these bounds apply to every slot separately,
also when the intervals \(J_i\) differ.

\subsection{Several supports and arbitrary orientations}

\begin{proof}[Proof of Theorem~\ref{th:rel}]
First count all relations having at least one bad slot. Fix such a
slot, restrict its sum to the bad set, and leave all other slots
unrestricted. The expectation of the product of the character sums
with coefficients one counts these relations exactly. H\"older with
exponent \(r\), \eqref{eq:badgain} and Proposition~\ref{prop:sharp}
with its extension above give a bound
\[
    X^{\eta-(\beta-\lambda)/2}(C_6(r+1))^r\prod_i\sqrt{L_i}.
\]
The \(r\) choices of the bad slot are harmless.

Next suppose every slot is good. First count lists with a repeated label in slots \(i,j\) and
\(g_i+g_j\ne0\). The sum on their common support has coefficient
\(g_i+g_j\). As in \eqref{eq:double}, its \(L^r\) norm is
\(\le X^\eta\sqrt{\min(L_i,L_j)}\), by the rough bound.
H\"older on this sum and the other \(r-2\) sums (with a factor one)
saves a factor \(X^{(1-\lambda)/2-\eta}\) before the \(X^{o(1)}\)
costs.

For the other lists, delete pairs of equal labels that cancel until
no such pair remains. Each deleted pair costs at most
\(\min(L_i,L_j)\le\sqrt{L_iL_j}\). The number of possible partial
pairings is at most \((r+1)^r\). An unmatched list leaves a nonempty
relation among distinct labels. A single good slot cannot be a
relation by \eqref{eq:qsize}.

Apply Lemma~\ref{lem:cut} to the remaining slots. A pair in case (ii)
costs at most
\[
   \ll \sqrt{L_iL_j}X^{-1/3+6\theta+\lambda}.
\]
With this pair fixed, bound the prescribed Fourier coefficient on the
other slots by H\"older and the individual norms. In case (i) use
\eqref{eq:assembly} and
\[
      \left\|\prod_{i\in I}F_i\right\|_2
      \le \prod_{i\in I}\|F_i\|_{2|I|}
      \le (C_7(r+1))^{|I|}\prod_{i\in I}\sqrt{L_i}
\]
for a nonempty group, and likewise for the other group. These are
bounds for the original good supports, since we can drop all conditions
between the groups after fixing the bins. Both cases save a fixed
power of \(X\) after all \(X^{o(1)}\) losses. This proves
\eqref{eq:rel}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:mixed}]
Expand the linear forms, resolving real and imaginary parts into
characters and conjugates. For matched lists the prime factors
prescribed on \(\calS\) cancel too, so the expectations in the original
and independent models agree. In the independent model unmatched lists
give zero. In the original model each such term is bounded in modulus
by the coefficient bound times the indicator of \eqref{eq:relation}.
Theorem~\ref{th:rel} pays for these terms, even after the
\(O(1)^r\) choices of polynomials, coordinates and orientations.

For the comparison of the independent and Gaussian models, partition
the slots by identical labels. Any singleton forces zero in both
models, and partitions into pairs agree by equality of the covariance
matrices. For a block \(I\) of size at least two the count divided by
the normalization is at most
\[
       \frac{\min_{i\in I}L_i}{\prod_{i\in I}\sqrt{L_i}}
       \le \big(\min_{i\in I}L_i\big)^{1-|I|/2}.
\]
A block of size at least three therefore saves \(X^{(1-\lambda)/2}\)
in the denominator. The number of partitions, the coefficient bounds
and all Gaussian absolute moments together cost at most
\((C_8(r+1))^{O(r)}=X^{o(1)}\).
\end{proof}

%% file: responses.tex
\section{Bounded functions of the observations}\label{sec:responses}

Counting products of phases controls linear functions of their real
and imaginary parts. For an arc of the circle the Fourier series of its
indicator need not be absolutely summable. We will instead count the
lists on which \emph{any} bounded centred tests can distinguish the
arithmetic and independent models.

Let \(\mathcal A\) be a compact metrizable abelian group, written
multiplicatively. Choose independent Haar variables \(f(p)\) in
\(\mathcal A\) and extend completely multiplicatively. A prescription
on \(\calS\) is allowed. At each active label take
\begin{equation}\label{eq:test}
   Y_\alpha=\psi_\alpha(f(m_\alpha)),\qquad
   \int_{\mathcal A}\psi_\alpha\,d\mu=0,\qquad
   \|\psi_\alpha\|_\infty\le C_{12},
\end{equation}
where \(\mu\) is Haar probability and the maps into \(\R^{d_0}\)
are Borel with the bound holding pointwise. The centring is with
respect to Haar probability, even if a particular arithmetic observation
has a different law. Use fresh independent Haar variables per label
for \(Y^*\). For \(Z\) use independent centred Gaussian vectors with
covariances
\[
           \Sigma_\alpha=\int_{\mathcal A}
                       \psi_\alpha\psi_\alpha\trp\,d\mu .
\]
As before, inactive labels give zero in all models.

\begin{thm}\label{th:tests}
Corollary~\ref{cor:mixed} and Theorem~\ref{th:couple} hold for
\eqref{eq:test} in either of the following settings.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The assumptions on polynomials and supports of \(\sgnE\) or
\(\sgnR\) hold. The group \(\mathcal A\) is arbitrary.
\item Every positive integer power map on \(\mathcal A\) is
surjective, as on a torus. The polynomials meet the assumptions of
\(\ste\), and in place of \eqref{eq:noaff} we require that
for \(P\ne Q\), \(a,c\in\Q_{>0}\) and \(b\in\Q\),
\begin{equation}\label{eq:noaffpower}
          P(X)^{\deg Q}\ne c\,Q(aX+b)^{\deg P}.
\end{equation}
No square-divisor estimate is needed.
\end{enumerate}
The positive exponents in the conclusions may be decreased.
The constants may additionally depend on \(C_{12},d_0\).
They are independent of the tests and of the group.
\end{thm}

For a single polynomial case (ii) requires only two distinct roots
and positive leading coefficient. In a family, \(P\) and \(P^2\)
illustrate the need for \eqref{eq:noaffpower}. With circle values,
testing the first observation by \(\Re(z^2)\) and the second by
\(\Re z\) gives identical variables. For linear tests the weaker
\eqref{eq:noaff} still suffices.

\subsection{How to choose a pivot with unrestricted frequencies}

\begin{lem}\label{lem:freq}
In setting (ii), Theorem~\ref{th:rel} holds with arbitrary nonzero
integer \(g_i\).
\end{lem}
\begin{proof}
Put \(R=\lceil100C\rceil\). Use \(\theta=1/(1000R)\), and define \(\beta,\lambda,\eta\)
as before. Goodness still uses \(q_\alpha^{\min}\), the full value
outside \(\calS\). The exceptional-set and rough norm estimates apply
without change. In the one-support induction with a fixed coefficient
\(g\ne0\), multiplication by \(g\) does not affect a relation of
integral vectors. Thus the moment bound is already proved by the same
induction with the smaller \(\theta\).

In the distinct-label step of the mixed bound choose a pivot maximizing
\[
                        |g_i|\log m_i .
\]
Put \(a=|g_*|\), \(q=q_*^{\min}\). For a subsum \(u\) of the
other vectors use the real overlap
\[
       \Delta(u)=\prod_{p\mid q} p^{\min(v_p(q),|u_p|/a)} .
\]
It satisfies \(\Delta(u)\Delta(v)\ge q\) and
\(\Delta(u\pm b_j)\le\Delta(u)\Delta(b_j)\), by the same argument
as \eqref{eq:cover}. If both overlaps are at least \(T\) at some
central cut, round the exponents upwards. The resulting integers
are \(D_q(u),D_q(v)\) for
\(W(u)=\prod_p p^{\lceil |u_p|/a\rceil}\). Lemma~\ref{lem:schur}
applies, since \(a\) is fixed by the pivot slot once it is chosen,
and only the prime support of \(W(u)\) is needed to count its divisors
of size at most \(X^C\). The maximality condition is dropped for
the matrix bound.

Otherwise Lemma~\ref{lem:cut}'s walk gives a \(j\) with
\(\Delta(b_j)>m_* X^{-3\theta}\). Here it matters that we have
\emph{not} rounded. Write \(w=|g_j|/a\), \(\ell_i=\log_X m_i\),
\(v_i=(v_p(m_i))_p\), and \(|z|_X=\sum_p|z_p|\log_X p\), including
the prescribed primes. The common mass of \(v_*\) and \(w v_j\)
is larger than \(\ell_*-3\theta\). By maximality \(w\ell_j\le\ell_*\).
Subtracting twice the common mass gives
\begin{equation}\label{eq:weightdistance}
     |v_*-w v_j|_X\le6\theta,\qquad
     0\le\ell_*-w\ell_j\le3\theta,\qquad w\ge1/(2C).
\end{equation}
The last bound follows from \(1\le\ell_i\le C\) for good arguments.

We need small \emph{integer} powers to recover a plane curve.
Among the fractional parts of \(0,w,\ldots,Rw\) two lie in the same
one of \(R\) equal intervals. Thus some integers \(1\le l\le R\)
and \(h\) satisfy \(|lw-h|\le1/R\). Here \(1\le h\le RC+1\)
since \(1/(2C)\le w\le C\). By \eqref{eq:weightdistance},
\[
          |l v_*-h v_j|_X
           \le 6R\theta+C/R<1/50 .
\]
So \(m_*^{l}/m_j^h\) has numerator and denominator at most \(X^{1/50}\)
in lowest terms. This step uses no relation between the locations
and lengths of the two argument intervals.

Apply the convex-arc argument of Lemma~\ref{lem:curve} to the two
powers. An affine identity requires \(l\deg P_*=h\deg P_j\).
It would imply the identity excluded by \eqref{eq:noaffpower}
for different polynomials, by comparing the multiplicities of
all roots and then the rational leading coefficients. For the
same polynomial it would force the labels to agree. There are only
boundedly many choices for \(l,h\), so the total cost is
\[
           \ll X^{1/25}(M_*M_j)^{1/3}.
\]
This saves a fixed power relative to \(\sqrt{L_*L_j}\), completing
the distinct-label step and the proof.
\end{proof}

\subsection{An integer lattice detects the exceptional lists}

In a list of \(r\) slots let \(\alpha_1,\ldots,\alpha_s\) now denote
its distinct labels, each listed once. Form the integer lattice
\[
 \Lambda=\operatorname{span}_{\Z}
     \{(v_p(m_{\alpha_1}),\ldots,v_p(m_{\alpha_s})):p\notin\calS\}
                          \subset\Z^s .
\]
For case (i) call \(j\) free if the \(j\)-th coordinate vector \(e_j\)
belongs to \(\Lambda\). In (ii) use membership in
\(\Lambda\otimes\Q\) inside \(\Q^s\).

A free coordinate can be translated by an arbitrary group element
while keeping all other labels unchanged in law jointly with it.
Indeed, write \(e_j\) as a combination of rows and translate the
prime variables by the corresponding powers of that element. In the
rational case first clear a denominator \(d'\), then take a
\(d'\)-th root of the desired translation in \(\mathcal A\). Haar
invariance at the primes proves the required invariance of the joint
law. Averaging the translation against Haar probability shows that
the coordinate is Haar and independent of all the others together.

Let \(J\subset[1,s]\cap\Z\) be the set of nonfree coordinates.
Call a list exceptional if \(J\) is nonempty and contains every label
of multiplicity one. On a nonexceptional list the two expectations
of a product of centred tests agree. If \(J\) is empty all distinct
observations are independent Haar. Otherwise a free singleton forces
both expectations to vanish.

\begin{lem}\label{lem:exception}
For either setting in Theorem~\ref{th:tests}, with parameters as in
the corresponding relation bound, the number of exceptional lists
is
\begin{equation}\label{eq:exception}
                    \ll X^{-c}\prod_{i=1}^r\sqrt{L_i}
\end{equation}
for some \(c>0\). If the lower restrictions on the \(L_i\) are relaxed
to \(1\le L_i\le M_i\), the bound
\(X^{2\eta r}\prod_i\sqrt{L_i}\) holds for all large \(X\).
\end{lem}
\begin{proof}
There are \(X^{o(1)}\) possible lattices. To see this, choose
\(d'\) independent rows spanning the rational row space. Projection
onto \(d'\) appropriate columns is injective on this space. The
first rows project to a lattice in \(\Z^{d'}\) of index the absolute
value of the corresponding minor, at most
\((C_{13} r\log X)^r\) by the entry bound. Each added row not already
generated divides the index by a factor at least two. Thus
\(O(r\log(r\log X))\) rows suffice. Each has \(s\le r\) entries
in \([0,C_{13}\log X]\cap\Z\). This gives at most
\[
     \exp\big(O(r^2\log^2(r\log X))\big)=X^{o(1)}
\]
choices, since \(\kappa<1/4\). Rank zero gives just the zero lattice.

Fix a partition into equal labels and one possible lattice. In (i)
take \(\Gamma=\Z^s/\Lambda\) and the images \(g_j\) of \(e_j\).
They are nonzero exactly on \(J\), and
\(\sum_{j\in J} v_p(m_{\alpha_j})g_j=0\) for each unprescribed
prime. In (ii) take the rational quotient by the row space.
Choose a rational linear functional nonzero on each surviving vector,
which is possible by avoiding finitely many proper hyperplanes.
Clear denominators to get integer coefficients nonzero exactly on
\(J\). This choice is made once for the lattice.

For each \(j\in J\) retain a representative slot \(i(j)\) of smallest
\(L_i\) among those carrying the label. The relation on these distinct
labels is unmatched. Apply Theorem~\ref{th:rel} or
Lemma~\ref{lem:freq}, dropping any further restriction that the list
produce the chosen lattice. Each label outside \(J\) has multiplicity
at least two, so its possible arguments cost at most the product
of the square roots of its \(L_i\)'s. The same product bounds the
representative cost \(\sqrt{L_{i(j)}}\) on each block in \(J\).
The \(X^{o(1)}\) choices of lattice and partition are harmless.
For the relaxed support sizes just use H\"older and
Lemma~\ref{lem:rough} to count the relation on \(J\) with cost at most
\(X^{\eta|J|}\prod_{j\in J}\sqrt{L_{i(j)}}\), allowing coincidences
after fixing the coefficients. Absorb the choice factors in
\(X^{\eta r}\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:tests}]
Expand each linear form in its labels. Off the exceptional lists
the expectations agree with the independent ones. On the exceptional
lists the product is bounded in absolute value by \(O(1)^r\), so
Lemma~\ref{lem:exception} proves the independent comparison. The
Gaussian replacement uses only the first two moments of a label and
the absolute moment bounds in the proof of Corollary~\ref{cor:mixed}.
For a single sum on any support of size at most \(L\), the relaxed
estimate in Lemma~\ref{lem:exception}, together with the independent
even moments, gives an \(L^{2k}\) bound \(O(X^{3\eta}\sqrt L)\)
for \(2k\le K_0\). Indeed the independent expansion has only
partitions without singletons, costing \(O((C_{14}k)^{2k}L^k)\).
These are the only moment inputs in the next section's proof of
Theorem~\ref{th:couple}. The fine-scale estimate there also holds
with \(3\eta\) in place of \(\eta\), since \(6\eta<\lambda/4\).
The proof thus gives the asserted coupling.
\end{proof}

For \eqref{eq:moment} one can even use a different scalar test in
each slot. At a shared label the tests use the same group element.
The Gaussian vector there has their Haar Gram matrix as covariance.
The proof bounds each product separately, so only a common pointwise
bound and individual centring are needed. This observation will let
us increase the number of arc endpoints in Section~\ref{sec:emp}.

For the rest of the path results we include these bounded observations,
using \(V_N=\sum_{n\le N,P} A_{P,n}\Sigma_{P,n}A_{P,n}\trp\) in
place of the identity-covariance clock.

%% file: coupling.tex
\section{From moments to selected paths}\label{sec:couple}

We prove Theorem~\ref{th:couple}. The main point is to retain the
covariances between all the grids. The covariance matrix on a grid may
be singular, for instance when two windows share an endpoint.

\subsection{A Gaussian smoothing on the joint grid}

Let \(K\) be the largest even integer at most \(K_0=(\log X)^\kappa\)
and set \(a=\kappa/200\). Take a dyadic mesh with
\(K^{1/20}\le 2^{j_0}<2K^{1/20}\). The vector \(U\) of all real grid
coordinates of the selected paths has dimension \(m\le K^{1/10}\)
for large \(X\). Write \(V\) for the corresponding vector formed from
the same Gaussian labels across all windows. Each coordinate has the
form of Corollary~\ref{cor:mixed} with \(L_i=H_i\). Interpolation at
a fractional endpoint only changes a coefficient. Each Gaussian
coordinate has variance \(O(1)\).

For \(t\in\R^m\) with \(|t|\le K^{1/4}\), use the Taylor expansion of
\(\exp(i t\trp U)\) through degree \(K-1\). Its error in expectation is
at most \(\EE|t\trp U|^K/K!\). Since \(K\) is even we can compare this
moment too. Writing \(\varphi_U,\varphi_V\) for the characteristic
functions gives
\begin{align}
 |\varphi_U(t)-\varphi_V(t)|
 &\ll X^{-c}\sum_{l=0}^K\frac{\|t\|_1^l}{l!}
             +\frac{2\EE|t\trp V|^K}{K!} \notag\\
 &\le X^{-c+o(1)}+
       \left(\frac{C_9\sqrt m\,|t|}{\sqrt K}\right)^K .
       \label{eq:cf}
\end{align}
Here the implied constant can be absorbed by decreasing \(c\).
The second bound uses \(\Var(t\trp V)\ll\|t\|_1^2\le m|t|^2\).
In particular both terms are \(O(\exp(-c_1 K\log K))\).

Smooth the two laws by convolution with \(N(0,\sigma^2 I_m)\), where
\(\sigma=K^{-1/8}\). By Fourier inversion the uniform difference of
their densities is bounded by the integral of the left side of
\eqref{eq:cf} times \((2\pi)^{-m}\exp(-\sigma^2|t|^2/2)\).
Inside the ball use \eqref{eq:cf}. Outside it, the difference of the
characteristic functions is at most two and half the Gaussian exponent
gives a factor \(\exp(-K^{1/4}/4)\). The remaining integral costs
\(\exp(O(m\log K))\). The same cost covers the volume of
\([-K,K]^m\). Outside that cube, the probability for either smoothed
vector is \(O(\exp(-c_2 K\log K))\) by Markov's inequality at order
\(K\) on the individual coordinates, using \eqref{eq:moment}.
Thus the total variation distance is at most \(\exp(-c_3 K^{1/4})\).

Couple the smoothed vectors to be equal except for that probability,
using their common density minimum. Lift the coupling by drawing the
original data on either side conditionally on the respective smoothed
vector. For example, given the smoothed value \(y\),
weight the whole original law by
\(\exp(-|y-U|^2/(2\sigma^2))\) and divide by its integral. The
integral is positive, and multiplying back by the smoothed density
recovers the original joint law by Fubini. The same formula works on
the Gaussian side, even when the data include a continuous field.
In each marginal the smoothing noise is unchanged in law. Its largest
coordinate is at most \(K^{-1/16}\) except with probability
\(O(m\exp(-K^{1/8}/2))\). We have coupled all the grid coordinates to
within \(2K^{-1/16}\) with this additional error.

\subsection{Oscillations inside the mesh}

Fix a coordinate and a window. At level \(j\ge j_0\) with \(2^j\le H\)
an adjacent increment \(\Delta_j\) involves at most
\(\lceil H2^{-j}\rceil+1\le 3H2^{-j}\) arguments per polynomial.
Take \(h=\lfloor K^{1/64}\rfloor\). If \(H2^{-j}\ge M X^{-\lambda}\),
Corollary~\ref{cor:mixed} with normalization
\(\min(M,3H2^{-j})\) gives
\[
          \EE|\Delta_j|^{2h}\le (C_{10}h\,2^{-j})^h .
\]
This holds for either path. Taking the threshold \(2^{-j/4}\) and
summing over the increments gives a cost at most
\[
    \sum_{j\ge j_0}2^j(C_{10}h\,2^{-j/2})^h
       \le \exp(-c_4 K^{1/64}\log K),
\]
since \(1/64<1/40\).

For the remaining levels \(2^j>X^{\lambda/2}\).
Lemma~\ref{lem:rough}, applied to the separate character sums forming
an increment, or the relaxed estimate for the bounded tests in
Theorem~\ref{th:tests}, gives
\(\|\Delta_j\|_{2h}\ll X^{3\eta} 2^{-j/2}\).
The Gaussian estimate is at least as good for large \(X\).
The corresponding sum of error probabilities is bounded by
\[
       \sum_{2^j>X^{\lambda/2}}2^j(C_{11}X^{6\eta}2^{-j/2})^h
                 \ll \exp(-c_5 h\log X).
\]
Here \(\eta=\lambda/100\) matters. The finest dyadic spacing used is
less than two steps in the original window. Interpolation over the
remainder costs at most three times the largest normalized one-step
jump. This is \(O(H^{-1/2})\) for the original path and at most
\(H^{-1/4}\) for the Gaussian path except with probability
\(O(H\exp(-c_6\sqrt H))\), since individual jump variances are bounded
before normalization.

Approximate each time from below by its successive dyadic truncations.
The oscillation cost from level \(j_0\) onwards is
\(O(\sum_{j\ge j_0}2^{-j/4})=O(K^{-1/80})\).
Taking a union bound over the windows and their fixed numbers of
coordinates, both this error and the failure probability satisfy
\eqref{eq:couple}. This proves Theorem~\ref{th:couple}.

\subsection{A stable functional limit}

For the rest of the paper fix a sequence of weights with no dependence
on scale, except where specified. Set
\begin{equation}\label{eq:variance}
 V_N=\Cov(G_N)=\sum_{n\le N}\sum_{P:\,(P,n)\ {\rm active}}
                  A_{P,n}\Sigma_{P,n} A_{P,n}\trp .
\end{equation}
Use \(\Sigma_{P,n}=I_{d_0}\) on the original active labels and
the covariance of Section~\ref{sec:responses} for bounded tests.
This is the deterministic clock of the comparison process. Suppose
\begin{equation}\label{eq:linear}
                         V_N/N\longrightarrow Q .
\end{equation}
The matrix \(Q\) can be singular. The convergence
\(V_{\lfloor Nt\rfloor}/N\to tQ\) is uniform for \(0\le t\le1\),
by splitting off finitely many small indices.

\begin{cor}\label{cor:stable}
Under \eqref{eq:linear}, the interpolated process
\(S_{Nt}(Y)/\sqrt N\) converges in law in \(C([0,1],\R^{d_1})\)
to \(Q^{1/2}B(t)\), with \(B\) standard \(d_1\)-dimensional Brownian
motion. The convergence is stable with a limit independent of the prime
variables. Thus for every bounded random variable \(D'\) measurable
with respect to all primes and every bounded continuous path functional
\(\Psi\),
\[
 \EE\left[D'\Psi\big(S_{N\cdot}(Y)/\sqrt N\big)\right]
      \longrightarrow \EE[D']\,\EE\left[\Psi(Q^{1/2}B)\right].
\]
\end{cor}
\begin{proof}
For the Gaussian sums the finite-dimensional limits follow from
\eqref{eq:variance}--\eqref{eq:linear}. Each interpolated increment
over \(s,t\) has covariance norm \(O(N|s-t|)\) before normalization,
because the squared fractional step lengths are bounded by their sum.
The normalized fourth moment is \(O(|s-t|^2)\), giving tightness.
Theorem~\ref{th:couple} transfers this convergence uniformly after fixing
any finite set of prime values. This proves the displayed formula for
a bounded function of finitely many primes. Approximate a general \(D'\)
in \(L^1\) by such functions.
\end{proof}

%% file: iterated.tex
\section{Two laws of the iterated logarithm}\label{sec:lil}

Write \(S_n=S_n(Y)\), with the interpolation convention of
Section~\ref{sec:setup}. Our clock \(V_N\) is always \eqref{eq:variance}.
It need not agree exactly with the covariance of \(S_N\). Indeed
Corollary~\ref{cor:mixed} controls their difference at the scale \(N\).
The almost sure results apply also after any one fixed prescription
on finitely many primes.

\subsection{The limit set}

Let \(\calK_d\) consist of absolutely continuous maps
\(h:[0,1]\to\R^d\) such that \(h(0)=0\) and
\(\int_0^1|h'|^2\le1\). This is the unit-energy set in Strassen's
functional law \cite{Strassen}.

\begin{thm}\label{th:lil}
Assume \eqref{eq:linear}. Almost surely the paths
\[
           Z_N^{\circ}(t)=S_{Nt}/\sqrt{2N\LL N},\qquad 0\le t\le1,
\]
are relatively compact as \(N\to\infty\), with limit set
\(Q^{1/2}\calK_{d_1}\).
\end{thm}

\begin{proof}
Use an orthogonal change of coordinates followed by a fixed invertible
rescaling on the range of \(Q\), so that the limiting covariance is
\(I_d\) on this range and zero on its orthogonal complement.
We first prove the upper inclusion.

\smallskip
\noindent\emph{Dyadic times.}
Take \(N=2^j\). The error probabilities of \eqref{eq:couple} with
\(X=N\) are summable in \(j\). Thus any summable bound for a bad event
on the Gaussian paths transfers to the original paths after enlarging
the good set by a vanishing uniform error. This assertion compares
probabilities and uses the first Borel--Cantelli lemma on the original
space.

For clarity, a scalar Gaussian sum with independent increments and
total variance at most \(v\) has probability at most
\(2\exp(-z^2/(2v))\) of an absolute partial sum above \(z\).
Apply the exponential martingale to either sign, optimizing the
parameter at \(z/v\). This bound also controls linear interpolation.
The variances in the zero directions are \(o(N)\), hence the normalized
paths there converge uniformly to zero almost surely. For the other
coordinates, cover \([0,1]\) by \(O(1/\delta)\) intervals of length
at most \(3\delta\) so that each pair of times at distance at most
\(\delta\) is covered together. On each interval the unnormalized
variance is \(O(\delta N+1)\), including the rounding of endpoints.
The probability that the modulus of continuity of a normalized
Gaussian path exceeds \(\eps\) at distance \(\delta\) is therefore
\[
        \ll_{d_1}\delta^{-1}\exp(-c_7\eps^2\LL N/\delta)
\]
for fixed \(\delta>0\) and all large \(N\). For each \(\eps>0\) choose
\(\delta\) small enough to make this summable in \(j\). Taking a
countable sequence \(\eps\downarrow0\) gives equicontinuity, and the
paths start at zero. This proves relative compactness on the dyadic
subsequence.

For any fixed partition \(0=t_0<\cdots<t_s=1\) with rational points,
consider the energy on the first \(d\) coordinates,
\[
           \mathcal E_{\pi}(h)
              =\sum_{i=1}^s\frac{|h(t_i)-h(t_{i-1})|^2}{t_i-t_{i-1}} .
\]
For \(G_{N\cdot}/\sqrt N\) the vector of the increments divided by
\(\sqrt{t_i-t_{i-1}}\) has covariance tending to \(I_{ds}\).
For the additional normalization \(\sqrt{2\LL N}\), the probability
that the energy exceeds \(1+\eps\) is summable in \(j\).
Indeed the quadratic form before that normalization is dominated
in law by \((1+o(1))\chi^2_{ds}\), whose tail at
\(2(1+\eps/2)\LL N\) is \(O((1+\LL N)^{ds/2}(\log N)^{-1-\eps/2})\).
Use the coupling for each fixed partition, with a small slack in
\(\eps\). Every limit thus has energy at most one on all rational
partitions. This implies membership in \(\calK_d\). For example,
the polygonal interpolants on successive dyadic grids converge
uniformly and their derivatives have a weakly convergent subsequence
in the unit ball of \(L^2\). Testing against indicators of intervals
identifies the limiting derivative.

\smallskip
\noindent\emph{Intermediate times.}
For arbitrary \(N\) let \(M\) be the next power of two including \(N\),
and write \(b=N/M\in[1/2,1]\). We have
\[
 Z_N^{\circ}(t)
      =\sqrt{\frac{\LL M}{\LL N}}\,\frac{Z_M^{\circ}(bt)}{\sqrt b}.
\]
Along a subsequence we may pass to limits in both \(b\) and the
dyadic path. The map \(h(t)\mapsto h(bt)/\sqrt b\) preserves the
energy upper bound by change of variables. This proves compactness
and the upper inclusion for all \(N\), including the assertion for
the zero directions. If \(d=0\) the proof is complete.

\smallskip
\noindent\emph{Hitting a prescribed path.}
Work on the first \(d>0\) coordinates. Fix a polygonal function \(h\)
starting at zero, with energy \(E<1\). Choose an integer \(q\ge2\)
and a partition \(1/q=t_0<t_1<\cdots<t_s=1\). At \(N_j=q^j\) use the
event that for every \(i\) the vector
\[
     \frac{S_{N_jt_i}-S_{N_jt_{i-1}}}{\sqrt{N_j}}
\]
lies in the coordinate box of radius one about
\(\sqrt{2\LL N_j}\,(h(t_i)-h(t_{i-1}))\).
Here and below we use the transformed first \(d\) coordinates.
Call this event \(E_j\), and its Gaussian probability \(p_j\).
The Gaussian events at distinct \(j\) use disjoint increments, since
\(N_jt_0=N_{j-1}\) is an integer.

For \(J\le j\le2J\) the joint covariance of the unscaled-by-logarithm
Gaussian increments tends uniformly to the block diagonal matrix with
blocks \((t_i-t_{i-1})I_d\). Thus
\begin{equation}\label{eq:lilbox}
               p_j\ge J^{-E-o(1)} .
\end{equation}
Indeed, throughout the product box the negative logarithm of the
density is at most \((\mathcal E_{\pi}(h)+o(1))\log J+O(\sqrt{\log J}+1)\),
where here the partition energy only uses \([1/q,1]\) and is at most
\(E\). Changing the radius from one to \(1\pm O(J^{-a})\) changes
the probability by a factor \(1+o(1)\). To see this, dilate about
the centre and use the bounded inverse covariances, which bound the
change in log density by \(O(J^{-a}(1+\sqrt{\log J}))\).

Apply Theorem~\ref{th:couple} to one or two full paths with
\(X=q^J\), \(B=2\). The differences of endpoint errors are
\(O(J^{-a})\) and the exceptional probability is smaller than every
inverse power of \(J\). By the box estimates and Gaussian independence,
uniformly for distinct \(i,j\in[J,2J]\),
\begin{equation}\label{eq:second}
  \PP(E_j)=(1+o(1))p_j,\qquad
  \PP(E_i\cap E_j)=(1+o(1))p_i p_j.
\end{equation}
Since \(\sum_{j=J}^{2J}p_j\to\infty\), the variance of the number of
hits is little-oh of the square of its mean. The probability of at
least one hit tends to one. Hence almost surely there are infinitely
many hits, since for each fixed starting index the probability of some
later hit is one.

Take a countable dense collection of polygons of energy below one,
all integer \(q\) and rational partitions including arbitrarily fine
meshes. On the probability-one event just proved, compactness and the
upper inclusion give
\(\limsup_N\sup_{t\le1/q}|Z_N^{\circ}(t)|\le1/\sqrt q\), by
Cauchy--Schwarz on the limit functions. The same bound holds for
\(h\). At a hit, the increments of the normalized path across the
fixed mesh differ from those of \(h\) by \(o(1)\), so the error on
the mesh is at most \(2/\sqrt q+o(1)\). Equicontinuity controls the
rest. Taking \(q\) large and the mesh sufficiently fine gives
arbitrarily close returns to \(h\). The closure of these polygons is
\(\calK_d\), by polygonal approximation and scaling. Undo the
coordinate transformation to finish.
\end{proof}

\subsection{A clock and its Brownian interpolation}

In the scalar case assume \(V_N\sim vN\) for \(v>0\). There is a fixed
\(C_0'\) with \(0\le V_n-V_{n-1}\le C_0'\). The Gaussian comparison
has the law of \(B(V_n)\) for a standard scalar Brownian motion \(B\).
For \(n\le M\) the maximum gap between the sampled values and the
Brownian path on the corresponding clock intervals exceeds \(z\)
with probability at most
\begin{equation}\label{eq:clockgap}
                 4M\exp(-z^2/(2C_0')) .
\end{equation}
This follows from reflection and a union bound, and applies also to
a consecutive block of clock intervals. With harmless changes to the
constant it controls linear interpolation.

\begin{thm}[Chung's constant]\label{th:chung}
For the scalar clock above, almost surely
\[
  \liminf_{N\to\infty}\sqrt{\frac{\LL V_N}{V_N}}
                     \max_{0\le n\le N}|S_n|=\frac{\pi}{\sqrt8}.
\]
\end{thm}

\begin{proof}
For \(b>0\) write \(R(V)=\sqrt{V/\LL V}\) for large \(V\).
The Brownian small-ball probability is
\begin{align}
 \PP\{\sup_{s\le V}|B(s)|\le bR(V)\}
 &=\frac4\pi\sum_{j\ge0}\frac{(-1)^j}{2j+1}
       \exp\left(-\frac{(2j+1)^2\pi^2\LL V}{8b^2}\right)\notag\\
 &\sim\frac4\pi(\log V)^{-\pi^2/(8b^2)}. \label{eq:ball}
\end{align}
For the series, rescale to the interval \((-1,1)\) and solve the
Dirichlet heat equation with generator \(\tfrac12\partial_{xx}\)
and initial value one. At zero its cosine expansion has the displayed
coefficients and eigenvalues. The estimate is stable under changes
\(b\mapsto b+o(1/\LL V)\) for fixed \(b>0\).

For \(V=V_N\), \eqref{eq:couple} and \eqref{eq:clockgap} with
\(z=N^{1/4}\) transfer \eqref{eq:ball}, with relative error \(o(1)\),
to \(\max_{n\le N}|S_n|\). Indeed their changes in \(b\) are
\(O(\sqrt{\LL N}((\log N)^{-a}+N^{-1/4}))\), and the exceptional
probabilities are negligible. At \(N_j=\lfloor q^j\rfloor\) with
fixed \(q>1\) the probabilities are summable in \(j\) for
\(b<\pi/\sqrt8\). Monotonicity of the maximum and
\(R(V_{N_{j+1}})/R(V_{N_j})\to\sqrt q\) give the lower bound on
letting \(q\downarrow1\) and \(b\uparrow\pi/\sqrt8\) through sequences.

For the other direction take \(N_j=j^j\) and \(b>\pi/\sqrt8\).
Use the event
\[
 \max_{N_{j-1}\le n\le N_j}|S_n-S_{N_{j-1}}|\le bR(V_{N_j}).
\]
Its Gaussian analogue uses clock length \(V_{N_j}-V_{N_{j-1}}\).
Since \(V_{N_{j-1}}/V_{N_j}=O(1/j)\), the change of length in the
exponent of \eqref{eq:ball} is \(o(1)\). The Gaussian probabilities
are therefore \(p_j\sim(4/\pi)(\log V_{N_j})^{-\pi^2/(8b^2)}\).
They sum to infinity even on \(J\le j\le2J\) as \(J\to\infty\).
The Gaussian blocks are independent. Using \(X=J^J\), \(B=3\) for
large \(J\), the single and double comparisons give
\eqref{eq:second} for these events by the same radius stability.
The second moment argument yields infinitely many hits almost surely.
Finally Theorem~\ref{th:lil} gives
\[
 \max_{n\le N_{j-1}}|S_n|/R(V_{N_j})=O((\log j)/\sqrt j)=o(1)
\]
almost surely. Let \(b\downarrow\pi/\sqrt8\).
\end{proof}

%% file: records.tex
\section{Records on a logarithmic clock}\label{sec:records}

Keep the scalar assumptions \(V_N\sim vN\), \(v>0\). The level
\(u_J(x)\) is given by \eqref{eq:level}. We omit all \(n\) with
\(V_n=0\) from a maximum over standardized observations.

\begin{thm}[Darling--Erd\H{o}s law]\label{th:de}
Let \(g(y)=y\) or \(g(y)=|y|\), and take \(\nu=1\) or \(2\),
respectively. For \(J=\log V_N\) and fixed \(x\in\R\),
\[
 \PP\left\{\max_{\substack{1\le n\le N\\V_n>0}}
                 g(S_n/\sqrt{V_n})\le u_J(x)\right\}
    \longrightarrow \exp(-\nu e^{-x}) .
\]
\end{thm}

In the Gaussian process the clock change \(s=\log V\) leads to the
stationary Ornstein--Uhlenbeck process
\[
             Y(s)=e^{-s/2}B(e^s),\qquad
             \EE[Y(s)Y(t)]=e^{-|s-t|/2}.
\]
In this section \(Y(s)\) denotes this scalar process. We first give
the local estimates needed for the Gaussian comparison. Put
\(\phi(y)=e^{-y^2/2}/\sqrt{2\pi}\).

\subsection{One block and its neighbours}

\begin{lem}\label{lem:ou}
For fixed \(h>0\), as \(u\to\infty\),
\[
      \PP\{\sup_{0\le s\le h}g(Y(s))>u\}
                \sim \nu h\,u\phi(u)/2.
\]
Let \(u=u_J(x)+o(1/u_J(x))\), and let \(A_j\) be exceedance of
this level on \([j,j+1]\). Then
\begin{align}
 \PP(A_j)&\sim \nu e^{-x}/J,\qquad
 \PP(A_j\cap A_{j+1})=o(J^{-1}), \label{eq:adjacent}\\
 \sup_{|j-l|\ge2}\PP(A_j\cap A_l)&\ll J^{-1-c_8}
                   \quad\text{for some }c_8>0. \label{eq:separated}
\end{align}
\end{lem}
\begin{proof}
First take \(g(y)=y\). With the process started at \(u\), its
expected time above \(u\) up to time \(h\) equals
\[
 K_u(h)=\int_0^h
    \overline\Phi\left(u\sqrt{\frac{1-e^{-s/2}}{1+e^{-s/2}}}\right)\,ds
       \sim \frac{2}{u^2}.
\]
Indeed the quotient is \(\tanh(s/4)\). Substitute \(s=z/u^2\)
and use \(\tanh(s/4)\gg_h s\) on this interval. Dominated convergence
gives \(u^2K_u(h)\to\int_0^\infty\overline\Phi(\sqrt z/2)\,dz=2\).

In stationarity the expected occupation time is \(h\overline\Phi(u)\).
The contribution from \(Y(0)>u\) is \(o(\overline\Phi(u))\), by
integrating \(\PP(Y(0)>u,Y(s)>u)\). For fixed \(s>0\) this joint
probability divided by \(\overline\Phi(u)\) tends to zero by the
normal tail of \(Y(0)+Y(s)\), and the ratio is bounded by one.
Let \(p_h\) be the probability of starting below \(u\) and hitting
\(u\) by time \(h\). Apply the strong Markov property at the hit.
The expected occupation up to \(h\) on these paths is at most
\(p_h K_u(h)\), while up to \(h+\delta\) it is at least
\(p_h K_u(\delta)\) for fixed \(\delta>0\). Thus
\[
 \frac{(h-o(1))\overline\Phi(u)}{K_u(h)}
             \le p_h\le \frac{(h+\delta)\overline\Phi(u)}{K_u(\delta)} .
\]
Let \(\delta\downarrow0\) after taking the limit in \(u\).
Starting above \(u\) has lower order probability. Hits and strict
exceedances give the same leading term, also by squeezing with
the higher level \(u+u^{-2}\). Mills' ratio gives the first assertion.

We record a discretization bound to handle both signs and separated
blocks. On an interval of fixed length use a mesh of width at most
\(u^{-6}\) with \(O_h(u^6)\) points. Except with probability
\(O_h(\exp(-c_9u^4))\), the process differs from its value at the
preceding mesh point by at most \(1/u\). In fact with this error all
mesh values are at most \(u^2\) in absolute value. From a mesh value
\(y\), the subsequent process at time \(t\) has representation
\(e^{-t/2}(y+B'(e^t-1))\) for a fresh Brownian motion \(B'\).
The deterministic drift is \(O(u^{-4})\) and reflection bounds the
remaining error, including the union over the mesh.

If both signs exceed on the same interval, a mesh pair in opposite
signs exceeds \(u-1/u\). Its signed correlation is nonpositive.
The sum of the signed values has variance at most two, so the probability
after the union bound is \(O_h(u^{12}e^{-(u-1/u)^2})\) plus the
discretization error. This is \(o(u\phi(u))\), proving the claim
for \(g(y)=|y|\). For the two separated unit intervals the absolute
correlation of every pair is at most \(\rho=e^{-1/2}<1\). The same
argument gives
\[
        \ll u^{12}\exp\left(-\frac{(u-1/u)^2}{1+\rho}\right)
                      +\exp(-c_9u^4),
\]
which proves \eqref{eq:separated}. Finally
\(J u\phi(u)/2\to e^{-x}\) by \eqref{eq:level}. Apply the first
assertion at \(h=1,2\) and subtract to get \eqref{eq:adjacent}.
\end{proof}

\subsection{Factorial moments of the exceedance count}

Fix \(0<\delta<1\). On the integer blocks with
\(\lceil\delta J\rceil\le j<\lfloor J\rfloor\) let \(C_J\)
count the Gaussian events \(A_j\). With \((n)_r=n(n-1)\cdots(n-r+1)\)
we claim that, for every fixed \(r\ge1\),
\begin{equation}\label{eq:factorial}
       \EE(C_J)_r\longrightarrow ((1-\delta)\nu e^{-x})^r .
\end{equation}
The same holds at either perturbed level in Lemma~\ref{lem:ou}.

For two events depending on time ranges separated by \(d\ge1\),
the error in replacing their joint probability by a product is
\(O(e^{-d/2})\). By the Markov property it suffices to compare the
joint law of the endpoint values to their product law. The bivariate
normal density with correlation \(\rho'\) has derivative in
\(\rho'\) of bounded \(L^1\) norm for \(|\rho'|\le e^{-1/2}\).
Indeed it is the density times a quadratic polynomial with bounded
coefficients. Integrate the derivative from zero to \(e^{-d/2}\).

Sort the \(r\) distinct indices. Group consecutive ones when their
difference is at most \(D_J=\lceil(2r+6)\log J\rceil\), breaking
the list at larger gaps. Repeated use of the preceding estimate
replaces each intersection probability by the product of those of
the groups with total error \(O_r(J^r e^{-D_J/2})=o(1)\).
Lists with only singleton groups give the right side of
\eqref{eq:factorial}, since the discarded choices of close indices
number \(O_r(J^{r-1}D_J)\) among ordered tuples.

For the other lists, sum the probability of each group over its
possible positions, dropping separation constraints between groups
for this upper bound. Singletons cost \(O(1)\) after summation.
A group consisting of just two adjacent indices costs \(o(1)\),
since its first index determines both positions. Every other
nonsingleton group contains two indices differing by at least two.
A group of size \(l\) of this kind costs
\(O_r(J D_J^{l-1}J^{-1-c_8})=o(1)\). This proves
\eqref{eq:factorial}. In particular the probability of no exceedance
tends to \(\exp(-(1-\delta)\nu e^{-x})\), by the successive upper and
lower inclusion--exclusion bounds and then the exponential series.

\subsection{Transferring blocks and controlling the beginning}

\begin{proof}[Proof of Theorem~\ref{th:de}]
For the block \([j,j+1]\) use the indices with
\(e^j\le V_n\le e^{j+1}\) and \(n\le N\).
Let \(M_j\) be the last such index for a full block. For all large
\(j\) the set is nonempty and \(M_j\asymp e^j\) by the clock
assumptions. Include endpoints in both blocks when they coincide.
This convention does not affect a maximum.

For any fixed \(r\) of the full blocks above, couple the \(r\) paths
up to \(M_j\), using \(X=\exp(\delta J/2)\) and, for example,
\(B=4/\delta\). On block \(j\) the pointwise error after division
by \(\sqrt{V_n}\) is \(O_\delta(J^{-a})\). The Gaussian samples
are those of the same Brownian motion, even on different blocks.
Filling between them in the logarithmic variable changes the maximum
by \(O_\delta(J^{-a})\) except with probability smaller than any
inverse power of \(J\). To see this, every time of a full clock
interval is within \(C_0'\) of a sampled time there. Reflection
as in \eqref{eq:clockgap} bounds the Brownian oscillations by
\(O(e^{j/4})\), including the two ends of the interval. On this block
the standardized samples are all at most \(e^{j/4}\) in absolute
value with the same probability bound by a Gaussian union estimate.
The change of the factor \(V^{-1/2}\) over a bounded clock gap costs
a relative \(O(e^{-j})\). These estimates are uniform for the chosen
blocks.

It follows that each intersection probability is between the
Gaussian ones at levels \(u_J(x)\pm C_\delta J^{-a}\), up to a
uniform \(o(J^{-r})\). These perturbations are \(o(1/u_J(x))\).
Summing and applying \eqref{eq:factorial} at the two levels proves
the same limit for the original factorial moments. The same
inclusion--exclusion bounds apply. A possible final partial block
has probability \(O(1/J)\) of an exceedance by comparison with the
full block, extending the sums beyond \(N\) for this bound.

It remains to remove the initial cutoff. Use a single block at a time
with \(X=e^{j/2}\), \(B=4\), and write \(a_0>0\) for the corresponding
exponent. For \(j\ge (\log J)^A\) and \(A>2/a_0\), each block has
exceedance probability \(O(1/J)\) by the same comparison, with error
\(O(j^{-a_0})\) in the threshold and \(o(1/J)\) in probability.
The implied constant here is independent of \(\delta\). Thus the
cost up to \(\delta J\) in this range is \(O(\delta)+o(1)\).
At earlier positive clock times Theorem~\ref{th:lil} bounds the
standardized maximum almost surely by
\(O(1+\sqrt{\log\log J})\) with a path-dependent constant, since
\(\log V_n\le 1+(\log J)^A\).
This is \(o(u_J(x))\). Sending \(\delta\downarrow0\) proves the theorem.
\end{proof}

For the complete signs of Theorem~\ref{th:openingpaths},
\(V_n=n+O_P(1)\). Theorems~\ref{th:lil} and~\ref{th:chung} give its
first two conclusions. For the last, \(u_{\log V_N}(x)\) differs from
\(u_{\log N}(x)\) by \(o(1/\sqrt{\LL N})\). For \(n\ge(\log N)^2\)
the factors \(\sqrt{V_n/n}=1+O_P((\log N)^{-2})\) change a level of
size \(O(\sqrt{\LL N})\) by \(o(1/\sqrt{\LL N})\). The earlier times
are negligible by Theorem~\ref{th:lil}, as in the proof just given.
Squeezing with \(x\pm\eps\) proves Theorem~\ref{th:openingpaths}.

%% file: boundary.tex
\section{An integral test for moving boundaries}\label{sec:boundary}

The limsup in the law of the iterated logarithm leaves open what
happens just above the critical curve. For the scalar sums of
Section~\ref{sec:records} we obtain the classical upper and lower
class criterion of Erd\H{o}s, Feller, Kolmogorov and Petrovskii
(see \cite{Feller} for independent sums).

\begin{thm}\label{th:integral}
Let \(V_n\sim vn\), \(v>0\), and let \(b(t)>0\) be eventually
nondecreasing. Then
\[
  \PP\{S_n>\sqrt{V_n}\,b(V_n)\text{ infinitely often}\}
   =
  \begin{cases}
     0 &\text{if }\displaystyle\int^\infty b(t)e^{-b(t)^2/2}
                                      \,\frac{dt}{t}<\infty,\\[4pt]
     1 &\text{if the integral diverges}.
  \end{cases}
\]
The same conclusion holds for \(-S_n\) and for \(|S_n|\).
\end{thm}

For example, the boundary
\(\sqrt{2\log\log t+c\log\log\log t}\) is crossed infinitely often
almost surely exactly when \(c\le3\). A series can diverge too slowly
for its terms on \([J,2J]\) to give a useful number of expected hits.
We need the following comparison between scales whose logarithms
need not be comparable.

\subsection{Keeping the earlier sum in its own law}

Write \(U_m=S_m/\sqrt{V_m}\) for large \(m\).

\begin{lem}\label{lem:bridge}
Let \(D\) bound the polynomial degrees. There are \(c_*,\kappa_*>0\)
such that, for \(M\) sufficiently large and \(N\ge M^{10D}\),
\begin{equation}\label{eq:bridge}
  \left|\EE U_M^r U_N^s-\EE U_M^r\,\EE Z^s\right|\ll N^{-c_*},
  \qquad
  0\le r\le(\log M)^{\kappa_*},\quad
  0\le s\le(\log N)^{\kappa_*},
\end{equation}
where \(r,s\) are integers and \(Z\) is standard normal. The assertion
includes the tests of Theorem~\ref{th:tests} and allows a fixed finite
prescription of prime values.
\end{lem}

\begin{proof}
We detail how to use \eqref{eq:assembly} with a separate moment order
at each scale. Call slots at \(M\) early and those at \(N\) late.
In the one-scale estimates take \(X\) equal to the scale itself and
\(B=1\). Fix the same \(C>D+2\) for both scales, put
\(R=\lceil100C\rceil\) and take \(\theta=1/(1000R)\) throughout,
as in Lemma~\ref{lem:freq}. Fix \(\beta,\lambda,\eta\) accordingly.
Reduce \(\kappa_*\) so that the moment estimates allow orders up to
\(8r\) at \(M\) and \(8s\) at \(N\), and the divisor and lattice
estimates allow \(r+s\) slots at \(N\). We may suppose \(s\ge1\).

First remove bad arguments at the late scale only. Their normalized
sum has norm \(O(N^{-c_1'})\) up to order \(2s\) for some \(c_1'>0\),
by \eqref{eq:badgain} or the relaxed estimate after
Lemma~\ref{lem:exception}, using the bound \(O(N^{1-\beta})\)
on their number. The same holds for independent labels.
The full normalized sums have norms \(O(1+r)\) and \(O(1+s)\) at
orders \(2r,2s\) respectively, by the one-scale moment estimates.
Expand the difference of the powers, separating the early and late
products by Cauchy--Schwarz, then applying H\"older within each.
The total removal error is a negative power of \(N\), since
\((C_{17}(1+r+s))^{O(r+s)}=N^{o(1)}\).
Late good labels have arguments larger than \(M\) and values
\(\ge N^{2-2\theta}\) for large \(N\). Every early value is
\(O(M^D)\).

We compare the remaining product with one in which just the late
observations are replaced by fresh independent labels. For the bounded
tests use the lattice of Section~\ref{sec:responses} on all distinct
labels at both scales. If all late coordinates are free, the two
expectations agree. A free singleton at either scale also makes both
expectations vanish. Thus an error list has a relation on distinct
labels containing every singleton and at least one late label.
For case (i) use the quotient group, and for (ii) the integer
coefficients of Lemma~\ref{lem:exception}. There are \(N^{o(1)}\)
choices including the partitions. For the original linear circle
observations, where only \eqref{eq:noaff} is assumed, expand into
characters and conjugates. A term with all late labels matched agrees
exactly in the two expectations. Otherwise any contributing term has
a relation on the distinct labels of nonzero total coefficient,
including a late one. Here the coefficients after grouping can be
integers other than \(\pm1\). We explain below how to avoid this
issue in the mixed-degree case.

For the bounded tests, retain one slot per selected label and pay for
the remaining labels as in Lemma~\ref{lem:exception}. In case (i)
a pivot of maximal value is late. In case (ii) choose a late pivot
maximizing \(|g_i|\log m_i\) among late labels and use the real
overlap of Lemma~\ref{lem:freq}. In the two-overlap case the row and
column bounds use \(N\), since all prime supports together have
\(O((r+s)\log N)\) elements. They give a factor
\(\ll\sqrt N\,N^{-\gamma}\). In the large-transition case the other
label, if late, gives the same count as in Lemma~\ref{lem:curve}
or Lemma~\ref{lem:freq} at one scale. A transition to an early label
is impossible in (i), since its value is too small. In (ii) it costs
at most \(O(M N^{3\theta+\eta})\) pairs. Indeed the late value
is supported on primes of the early value except for a cofactor at
most \(N^{3\theta}\). Fix the early argument and apply
Lemma~\ref{lem:rankin}. This saves a power relative to \(\sqrt{MN}\).

For either side of the cut, split the product norm by
\[
  \left\|\prod_{i\in I}F_i\right\|_2
    \le \left\|\prod_{i\in I_{\rm early}}F_i\right\|_4
         \left\|\prod_{i\in I_{\rm late}}F_i\right\|_4 .
\]
H\"older within each group uses orders at most \(4r\) and \(4s\)
respectively. The single-support bounds in
Section~\ref{sec:mom} apply also to all early arguments, by
\eqref{eq:badgain} at their own scale. For an integer circle
coefficient of arbitrary nonzero size the single-support moments
are unchanged under common multiplication of exponents. Thus these
estimates cost the product of the square roots of the respective
scales times \(N^{o(1)}\). A prescribed sum after a transition costs
at most the same by splitting the remaining product in the same way.
No argument requires a late-scale good condition on an early label.
This proves the asserted saving for the bounded tests.

For the linear circle case retain the early slots with their original
orientations throughout. On the late slots use the repetition argument
of Section~\ref{sec:mom}. A same-orientation late repetition saves
\(N^{1/2-\eta}\) before \(N^{o(1)}\) factors by merging those two
slots and applying the rough norm, splitting the early and late
products as above. Otherwise delete cancelling late pairs. At least
one late slot remains. Its companions among the remaining late slots
have distinct labels, and all early labels are smaller than any late
one. Choose a largest value as pivot with the original absolute
exponent weight. The matrix bound applies without requiring distinct
early labels. A large transition must be to another late label, now
with the original orientation, so Lemma~\ref{lem:curve} applies
even with mixed degrees. This gives the same saving.

Finally restore the late bad terms in the independent model and
replace its \(s\)-th moment by the Gaussian one, using the single-scale
independent replacement of Corollary~\ref{cor:mixed} at \(N\).
The early moment multiplying this error is \(N^{o(1)}\).
All savings can be decreased to a common \(c_*>0\).
\end{proof}

\subsection{Positive polynomial bounds for rare exceedances}

For \(L\) large let \(k\) be the largest even integer below
\((\log L)^{\kappa_*}\), decreasing \(\kappa_*\) if needed. Uniformly
for \(1\le u\le3\sqrt{\LL L}\) there is a real polynomial \(P_{L,u}\)
of degree at most \(k\) such that
\begin{equation}\label{eq:majorant}
 \begin{gathered}
 P_{L,u}(y)\ge\one_{y>u}\quad(y\in\R),\qquad
 \sum_l |[y^l]P_{L,u}|\le L^{o(1)},\\
 \EE P_{L,u}(Z)=(1+o(1))\overline\Phi(u),\qquad
 \EE P_{L,u}(U_L)=(1+o(1))\overline\Phi(u).
 \end{gathered}
\end{equation}
For a proof put \(\delta=k^{-1/16}\), \(\sigma=k^{-1/8}\).
Smooth the indicator of \([u-\delta,k+\delta]\) by \(N(0,\sigma^2)\).
The result \(F(y)\) is at least \(1-O(\exp(-c k^{1/8}))\)
on \([u,k]\). In its Fourier inversion cut at \(|t|=k^{1/4}\)
and replace \(e^{ity}\) by its Taylor polynomial through degree
\(k-1\). By symmetry the resulting polynomial \(P_0\) is real.
Since the transform of the indicator is bounded by \(2k\),
\[
 |F(y)-P_0(y)|\le C_{18}e^{-c' k^{1/4}}+
       C_{18}k^{5/4}\frac{(k^{1/4}y)^k}{k!}.
\]
Add the right side to \(P_0\), together with a sufficiently large
multiple of \(e^{-c k^{1/8}}\) and \((y/k)^k\). The sum is
nonnegative everywhere, at least one on \([u,k]\), and at least
one for \(y>k\) by the last term. Its coefficient sum is
\(O(k^{5/4}\exp(k^{1/4})+1)\). The Gaussian averages of the two
degree-\(k\) corrections are \(O(\exp(-c'' k\log k))\).
Also \(\EE F(Z)\le\overline\Phi(u-2\delta)+O(\exp(-c k^{1/8}))\).
Since \(u\delta=o(1)\), this proves the Gaussian assertion. The
other expectation follows by \eqref{eq:moment} at \(L\), scaling
the weights by \(\sqrt{L/V_L}=O(1)\).

In particular for \(N\ge M^{10D}\), \(1\le u\le3\sqrt{\LL M}\) and
\(1\le w\le3\sqrt{\LL N}\),
\begin{equation}\label{eq:far}
 \PP\{U_M>u,\ U_N>w\}
    \le(1+o(1))\overline\Phi(u)\overline\Phi(w)
\end{equation}
uniformly as \(M\to\infty\). Apply \eqref{eq:bridge} to the two
polynomials. Their coefficient sums give a total error
\(N^{-c_*+o(1)}\), negligible relative to the product of the two
tails even when \(N\) is arbitrarily large compared with \(M\).

\subsection{Summing the crossing probabilities}

\begin{proof}[Proof of Theorem~\ref{th:integral}]
If \(b\) is bounded at infinity, the divergent conclusion follows
from Theorem~\ref{th:lil}. Otherwise \(b(t)\to\infty\), and monotonicity
shows that the integral and the series
\(\sum_j b(e^j)e^{-b(e^j)^2/2}\) converge or diverge together.
Use the blocks \(j\le\log V_n\le j+1\).

In the convergent case consider first \(b(e^j)\le 2\sqrt{\log j}\).
The comparison on one block in Section~\ref{sec:records}, with
Lemma~\ref{lem:ou}, bounds its crossing probability by
\(O(b(e^j)e^{-b(e^j)^2/2})\) plus a summable error. A threshold
change \(O(j^{-a})\) has relative tail cost \(1+o(1)\).
Larger boundary values are eventually not crossed by
Theorem~\ref{th:lil}. This proves convergence by Borel--Cantelli.

In the divergent case put
\(u_j=\max(b(e^{j+1}),\sqrt{\log j})\) and keep the indices for
which \(u_j\le2\sqrt{\log j}\). On the retained indices
\[
                    \sum_j u_j^2\overline\Phi(u_j)=\infty .
\]
Indeed, if the lower truncation is active infinitely often, then for
each such large \(j\) the terms on \([j/2,j]\) after truncation have
\(u_i\le\sqrt{\log j}\) and are all retained. Their sum grows
without bound. Otherwise use Mills' ratio and note that discarded
terms with \(u_j>2\sqrt{\log j}\) are summable.

For each retained \(j\) use the first indices \(n\) with
\[
  \log V_n\ge j+\tfrac14+l/u_j^2,
        \qquad 0\le l\le\lfloor u_j^2/2\rfloor,\quad l\in\Z .
\]
Each overshoot in log time is \(O(e^{-j})\), since the clock gaps
are bounded. A hit \(U_n>u_j\) is a crossing. Each hit has probability
\((1+o(1))p_j\), \(p_j=\overline\Phi(u_j)\), uniformly by
\eqref{eq:moderate} applied with the corresponding clock normalization.
Thus their total expected number diverges.

For points of blocks \(j\le i\le40Dj\), use the two-scale comparison
with \(X=e^{j/2}\) and \(B=100D\). It permits threshold changes of
\(O(j^{-a})\). The failure probabilities are summable over these
pairs, since
there are \(O_D(j(\log j)^2)\) pairs with an initial block \(j\).
The Gaussian comparison has correlation equal to the exponential of
minus half the log-time distance. For a pair in the same block of
grid separation \(d'\ge1\), one minus this correlation is at least
\(c d'/u_j^2\). The normal tail of the sum of the two coordinates
bounds the joint probability, up to the coupling error, by
\[
      \overline\Phi\left((u_j-O(j^{-a}))
                         \sqrt{\frac{2}{1+\rho}}\right)
        \ll p_j\exp(-c' d'),
\]
where \(\rho\) is the correlation. For
\(j<i\le j+20\log j\) the points are separated by a fixed positive
log-time distance. Since \(u_i\ge u_j\) the bound becomes
\(O(p_j e^{-c''u_j^2})\), enough for the \(O((\log j)^2)\)
choices per first point. The sum of both kinds of near-pair bounds
is \(O(1)\) times the expected number of hits, plus a bounded error.

For \(j+20\log j<i\le40Dj\) the correlation is \(O(j^{-10})\).
The normal total variation estimate in Section~\ref{sec:records}
and \(p_jp_i\gg_D j^{-4}/\log j\) give a joint upper bound
\((1+o(1))p_jp_i\), including the threshold changes.
For \(i>40Dj\), the later argument is at least the earlier argument
raised to \(10D\), for large \(j\), since \(V_n\sim vn\).
Use \eqref{eq:far} for exactly the same bound.

For hits counted between a starting block \(J_0\) and a terminal
block \(J_1\), the far-pair errors relative to products are uniformly
\(o_{J_0\to\infty}(1)\). For fixed large \(J_0\) the mean tends to
infinity as \(J_1\to\infty\). Cauchy--Schwarz applied to the count
and its indicator of being positive therefore gives probability at
least \(1-o_{J_0\to\infty}(1)\) of a hit after \(J_0\).
This proves infinitely many hits almost surely. Apply the result to
\(-S_n\) as well to obtain the remaining claims.
\end{proof}

%% file: affine.tex
\section{When different polynomials share observations}\label{sec:affine}

The exclusion \eqref{eq:noaff} concerns the labels to which independent
Gaussian variables are assigned. It need not exclude an observation
from a joint limit theorem. The following reduction also explains why
a covariance computed without conditioning on a few primes may be
insufficient.

\subsection{Clearing a rational affine change of variable}

Group a fixed family by the equivalence \(P_i(z)=c_i Q(a_i z+b_i)\)
with \(a_i,c_i\) positive rational and \(b_i\) rational. For one class
choose a common positive integer denominator \(l\) for the \(a_i,b_i\)
and write \(d=\deg Q\). The polynomial \(R(z)=l^d Q(z/l)\) has
integer coefficients, and
\begin{equation}\label{eq:reindex}
     P_i(n)=u_i R(s_i n+t_i),\qquad
     s_i=la_i\in\N,\quad t_i=lb_i\in\Z,\quad u_i=c_i/l^d.
\end{equation}
Use one representative \(R\) per class. These representatives satisfy
\eqref{eq:noaff}. In model \(\sgnE\) require \eqref{eq:H} for the
representatives, automatic under the factor condition of
Theorem~\ref{th:opening}. The other model assumptions are preserved
by the affine change. Finitely many nonpositive reindexed arguments
can be omitted in a normalized path limit.

Extend the underlying completely multiplicative function to positive
rationals by \(f(a/b)=f(a)/f(b)\). Prescribe the primes of the numerators
and denominators of the \(u_i\). Then \(f(u_i)\) is a fixed sign or a
fixed rotation of the two circle coordinates. In model \(\sgnR\)
multiply by the original squarefree indicator of \(P_i(n)\). Whenever
this is one, \(R(s_i n+t_i)\) is squarefree outside the prescribed
primes, as required in Section~\ref{sec:setup}. One may activate the
union of these supports and apply the separate indicators in the
weights.

Consequently, conditional on the specified primes, the comparison
for \eqref{eq:reindex} uses the \emph{same} Gaussian vector exactly
when the representative and reindexed argument agree. For paths,
form the vector of sums on the representative index \(m\), with one
coordinate for each progression \(m\equiv t_i\bmod s_i\), using
the required weights at \(n=(m-t_i)/s_i\). Evaluate that coordinate
at \(s_i Nt+t_i\). Rounding changes only a bounded number of terms.
Corollary~\ref{cor:stable} and Theorem~\ref{th:lil} apply to the
representative-index process when its covariance has the limit
\eqref{eq:linear}. The path limits then use the corresponding linear
time changes. For the iterated-logarithm limit set one may take
\(M=N\max_i s_i\) as common horizon. Restriction to these multiples
leaves the limit set unchanged, since consecutive such horizons differ
by a bounded number of bounded summands. For phases or signs the
unconditional law is obtained by averaging over the prescribed primes.

For example, the sums on \(P\) and \(2P\) in the complete sign model
are related by the random multiplier \(f(2)\). Their normalized
endpoint limit is \((Z,f(2)Z)\) with \(Z\) independent of \(f(2)\)
by Corollary~\ref{cor:stable}. Its coordinates are uncorrelated but
their absolute values agree.

For nonlinear observations in Theorem~\ref{th:tests}(ii), first
remove a common multiplicity. By factoring over \(\Q\), write each
polynomial as \(c_i' Q_i^{k_i}\), with \(c_i'>0\) rational and
\(Q_i\) integral with positive leading coefficient and greatest common
divisor of its root multiplicities equal to one. An affine identity
between powers of two such \(Q_i\)'s forces the exponents to agree
by taking the greatest common divisors of the multiplicities. It then
reduces to an ordinary affine identity up to a rational constant.
Apply \eqref{eq:reindex} to the \(Q_i\)'s. After prescribing the
additional fixed primes, the original observations are now bounded
functions of a single group variable at each representative label,
using maps \(z\mapsto f(c_i'u_i^{k_i})z^{k_i}\).
These maps preserve Haar probability by surjectivity of the power
maps. Collect all tests at a common label into one vector and use
its full Haar covariance. This gives the same reduction, with possible
correlations between different powers computed before the Gaussian
comparison.

\subsection{Two split quartics}

Take the complete sign model and the pair from \cite{PoulyQuartics},
\[
 F(n)=n(n+1)(n+2)(n+3),\qquad
 G(n)=n(n-1)(3n-1)(3n-2).
\]
Since \(F(3n-3)=9G(n)\), the observations of \(G\) for \(n\ge2\)
are exactly the observations of \(F\) at positive multiples of three.
Write \(S_F,S_G\) for the sums starting at \(n=2\), with linear
interpolation and zero before the first term. Split the \(F\)-sum
into multiples of three and the remaining indices. On the common
horizon \(3N\) their covariance per unit representative index in the
comparison is \(\operatorname{diag}(1/3,2/3)\) in the limit.
Let \(B_0,B_1\) be independent standard Brownian motions.

\begin{cor}\label{cor:quartics}
In \(C([0,1],\R^2)\),
\begin{equation}\label{eq:quartics}
  \frac{1}{\sqrt N}\big(S_F(Nt),S_G(Nt)\big)
      \ \Longrightarrow\
      \big(B_0(t/3)+\sqrt2 B_1(t/3),\ B_0(t)\big).
\end{equation}
For the additional normalization \(\sqrt{2\LL N}\), the almost sure
limit set is the image in \eqref{eq:quartics} of
\((h_0,h_1)\in\calK_2\) in place of \((B_0,B_1)\). In particular
\[
  \limsup_{N\to\infty}
       \frac{S_F(N)-S_G(N)}{\sqrt{2N\LL N}}=\frac2{\sqrt3}
                  \quad\text{almost surely}.
\]
\end{cor}
\begin{proof}
Apply the common-horizon reduction. The shift by \(-3\) and the
omission of \(F(1)\) have bounded cost. The factors in
\eqref{eq:quartics} are \(\sqrt3\) times the square roots of the two
densities. At time one the difference on the energy ball is the
functional
\[
    -\int_{1/3}^1 h_0'(s)\,ds+\sqrt2\int_0^{1/3}h_1'(s)\,ds.
\]
Its norm is \(\sqrt{2/3+2/3}\), attained by taking the derivative
proportional to the two coefficient functions.
\end{proof}

The cross-covariance at times \(s,t\) is \(\min(s/3,t)\).
Thus the endpoint mixed fourth moment is
\(1+2(1/3)^2=11/9\), recovering \cite[Corollary~1.3]{PoulyQuartics}.
Corollary~\ref{cor:mixed} justifies taking moments and gives a
power-saving error in this limit. The earlier, sharper count for
these special polynomials uses their particular arithmetic.
Here the same overlap also determines the whole pair of paths.

%% file: empirical.tex
\section{The empirical distribution of Steinhaus angles}\label{sec:emp}

For consecutive integers Najnudel \cite[Propositions~4.1 and~4.4]{Najnudel}
studied empirical measures of fixed blocks of completely multiplicative
phases, using the second moments of their Fourier coefficients.
Here the observation times are polynomial values and we seek a
comparison at the scale of the fluctuations.
For a Steinhaus function \(f\), knowing the first trigonometric
moment of the sample \(f(P(n))\) does not determine how many points
fall in a given arc. The lattice count of Section~\ref{sec:responses}
gives a comparison simultaneously over all initial arcs and all
initial segments of the sample.

Let \(P\in\Z[X]\) have positive leading coefficient and at least two
distinct complex roots. We assume \(P(n)>0\) for \(n\ge1\) by a fixed
translation of the argument if necessary. Starting the sum after
finitely many exceptional arguments makes no difference to the limits.
Write \(f(P(n))=\exp(2\pi i z_n)\), \(0\le z_n<1\). For \(s,t\in[0,1]\)
put
\begin{equation}\label{eq:emp}
  D_M(s,t)=\frac{1}{\sqrt M}
        \sum_{n\le Ms}\big(\one_{z_n<t}-t\big).
\end{equation}
Let \(\mathbb B\) be a standard continuous Brownian sheet on
\([0,\infty)\times[0,1]\), with covariance
\((s\wedge s')(t\wedge t')\). The Kiefer process \cite{Kiefer72}
\[
 K(s,t)=\mathbb B(s,t)-t\mathbb B(s,1)
\]
has covariance \((s\wedge s')(t\wedge t'-tt')\). Thus each time
increment is a scaled Brownian bridge in the arc coordinate.

\begin{thm}\label{th:emp}
Fix \(B\ge1\). There exists \(a>0\) such that, for any choice of
at most \((\log X)^a\) intervals \((b,b+M]\) with integer endpoints,
\(X\le M\) and \(0\le b\le X^B-M\), one can couple the fields
\[
 D_{b,M}(s,t)=M^{-1/2}\sum_{b<n\le b+Ms}(\one_{z_n<t}-t)
\]
with a single Kiefer process so that
\begin{equation}\label{eq:kiefer}
 \PP\left\{\max_{b,M}\sup_{s,t\in[0,1]}
      \left|D_{b,M}(s,t)-\frac{K(b+Ms,t)-K(b,t)}{\sqrt M}\right|
         >(\log X)^{-a}\right\}
    \le \exp(-(\log X)^a)
\end{equation}
for large \(X\). The constants depend only on \(P,B\).
The comparison is uniform after prescribing values at at most
\((\log X)^{1+\kappa}\) primes for a sufficiently small fixed
\(\kappa>0\).
\end{thm}

\subsection{Collecting errors across a partition}

Use the parameters for Theorem~\ref{th:tests}(ii), reducing \(\kappa\)
if needed. For a finite partition \(\mathcal D\) of \([0,1)\) into
half-open intervals of length \(p\), write
\(\psi_I(z)=\one_{z\in I}-p\). For a block of at most \(L\) arguments
in \((b,b+M]\), \(1\le L\le M\), let
\(F_I=\sum_{n\text{ in block}}\psi_I(z_n)\).
If \(2h\le K_0\) is even and \(L\ge M X^{-\lambda}\), then
\begin{equation}\label{eq:aggr}
   \sum_{I\in\mathcal D}\EE |F_I/\sqrt L|^{2h}
       \ll (C_{15}h)^{2h}\big(p^{h-1}+L^{1-h}\big)+X^{-c}.
\end{equation}
For arbitrary \(L\) the left side is at most \(X^{6\eta h}\)
for large \(X\).

To prove this, note that the exceptional lists in
Lemma~\ref{lem:exception} are independent of \(I\). Each such list
costs at most four after summing the absolute differences of its two
expectations over \(\mathcal D\), since for each outcome
\[
 \sum_I\left|\prod_{j=1}^{2h}\psi_I(z_{n_j})\right|
       \le \sum_I|\psi_I(z_{n_1})|\le2 .
\]
This eliminates a possible loss of \(1/p\). In the independent model
only partitions into \(b\le h\) blocks of size at least two survive.
Each costs at most \(L^b p^{b-1}\) after summation over \(I\), since
\(\EE|\psi_I|^k\le p\) under uniform measure for \(k\ge2\).
Divide by \(L^h\) and maximize over \(1\le b\le h\) at one of the
endpoints. There are at most \((2h)^{2h}\) partitions. The two
bounds on exceptional lists prove both estimates, absorbing the
subpolynomial factors in the second.

\subsection{The rectangular approximation}

\begin{proof}[Proof of Theorem~\ref{th:emp}]
Let \(k_0\) be the largest even integer at most \(K_0\). Use a dyadic
grid of level \(j_0\) in each variable with
\(k_0^{1/20}\le2^{j_0}<2k_0^{1/20}\). The total dimension is
\(O(k_0^{1/10+1/500})\le k_0^{1/8}\) for \(a=\kappa/500\). The smoothing argument in
Section~\ref{sec:couple} applies to this joint grid. Each factor in
a mixed moment may use its own centred indicator since the proof of
Lemma~\ref{lem:exception} uses only centring and boundedness.
For the Gaussian replacement use a Brownian bridge at each label,
evaluated at all required thresholds. It has exactly the covariance
of the centred indicators. In the proof of
Corollary~\ref{cor:mixed} the estimates on a single product of scalar
entries are independent of the number of different thresholds.
Accordingly the comparison vector has entries
\(M^{-1/2}(K(b+\lfloor Ms\rfloor,t)-K(b,t))\) on the grid, using
the same \(K\) for all intervals. The bound \(m\le k_0^{1/8}\) still gives exponential
decay in \eqref{eq:cf}, and \(m\log k_0=o(k_0^{1/4})\) in the
inversion bound. Replacing the floors in this comparison vector costs
at most \(k_0^{-1/16}\) outside an exponentially small error by a
Gaussian union bound, since the change in each normalized coordinate
has variance at most \(1/M\).

For the finer grids take \(h=\lfloor k_0^{1/64}\rfloor\) and
\(J_M=\lceil\log_2 M\rceil\). Consider rectangles of dyadic levels
\(j,k\) in time and arc length respectively, \(0\le j,k\le J_M\).
The rectangular difference of \(D_{b,M}\) on such a rectangle is
\(F_I/\sqrt M\) with \(p=2^{-k}\) and at most
\(L=\lceil M2^{-j}\rceil\le 3M2^{-j}\) arguments. For
\(M2^{-j}\ge M X^{-\lambda}\), summing its \(2h\)-th moment over
all rectangles at these levels gives by \eqref{eq:aggr}
\begin{equation}\label{eq:rect}
 \ll (C_{16}h)^{2h}\left(2^{-(j+k)(h-1)}+M^{1-h}\right)
              +3^h 2^{-j(h-1)}X^{-c}.
\end{equation}
For \(2^j>X^\lambda\) use instead
\(3^h2^{-j(h-1)}X^{6\eta h}\).

For \(\max(j,k)>j_0\), take the threshold
\[
              b_{j,k}=k_0^{-1/256}(1+j)^{-2}(1+k)^{-2}.
\]
After division by \(b_{j,k}^{2h}\), the sum over these levels is \(O(\exp(-c_{10} h\log k_0))\).
Here are the exponents. For the first term of \eqref{eq:rect} put
\(l=j+k\ge j_0\). The factors increasing with \(l\) cost at most
\((1+l)^{8h+1}\) including the number of choices. The exponential
\(2^{-l(h-1)}\) makes the sum dominated by its first term for large
\(j_0\), and
\[
              2/64+2/256<1/20
\]
leaves a strict saving in \(h\log k_0\). For the other terms of
\eqref{eq:rect}, factors of size \((\log X)^{O(h)}=X^{o(1)}\)
are harmless. For the small time blocks use \(6\eta<\lambda/4\).
The normalized Kiefer field has rectangular increment variance at
most \(2^{-j-k}\), so the first-term estimate applies to it alone
at all finer levels, with no truncation.

An anchored rectangle \([0,s]\times[0,t]\) on a dyadic grid is a
union of products of dyadic intervals, with at most one interval of
each size per axis. The sum over terms omitted at level \(j_0\)
therefore costs \(O(\sum_{j,k}b_{j,k})=O(k_0^{-1/256})\).
Use the time convention \((a,b]\) and the arc convention \([a,b)\)
in these differences. A remaining time interval beyond level \(J_M\)
changes the sum by at most \(1/\sqrt M\). In the arc coordinate, a
subinterval of the last cell has centred count bounded in absolute
value by that of the whole cell in absolute value plus \(M2^{-J_M}\).
The whole-cell term on any time prefix is controlled by the same
dyadic rectangle bounds. For \(K\) use continuity to pass to the
limit. All suprema of the step fields against continuous functions
are measurable, using one-sided approximation by rational points and
including the endpoints. Taking a union bound over the selected
fields proves \eqref{eq:kiefer}, for example with \(a=\kappa/500\).
\end{proof}

\subsection{The limit set of the empirical fields}

For \(g\in L^2([0,1]^2)\) put
\[
   (\mathcal T g)(s,t)=
       \int_0^s\int_0^1 (\one_{y<t}-t)g(x,y)\,dy\,dx .
\]
The image \(\mathcal H\) of the real unit ball under \(\mathcal T\)
is compact in the uniform norm. Indeed the kernels vary continuously
in \(L^2\), so the image is equicontinuous, and weak subsequential
compactness of the unit ball gives closedness.

\begin{cor}\label{cor:emp}
The bilinear interpolant of \(D_N\) on the grid of step \(1/N\) in
both coordinates converges in law in \(C([0,1]^2)\) to the Kiefer
process restricted to the unit square. Almost surely the fields
\(D_N/\sqrt{2\LL N}\), with or without this interpolation, are
relatively compact in the uniform norm and have limit set \(\mathcal H\).
In particular, with the classical empirical constant
\cite[Theorem~2]{Kiefer61},
\begin{equation}\label{eq:ks}
 \limsup_{N\to\infty}
 \frac{\sup_{0\le t\le1}|\sum_{n\le N}(\one_{z_n<t}-t)|}
      {\sqrt{2N\LL N}}=\frac12
        \qquad\text{almost surely}.
\end{equation}
\end{cor}

\begin{proof}
The distributional statement follows from \eqref{eq:kiefer},
Brownian scaling in the time coordinate and continuity of \(K\).
For compactness take \(N=2^m\) first. On the unit Kiefer field the
probability that a dyadic rectangle of levels \(j,k\), \(j+k\ge l_0\),
has absolute increment larger than
\(\sqrt{\LL N}\,2^{-(j+k)/4}\) for at least one such rectangle is at most
\[
         2\sum_{l\ge l_0}(l+1)2^l
                    \exp\big(-2^{l/2}\LL N/2\big).
\]
For \(l_0\) sufficiently large this is summable in \(m\).
The dyadic expansion of anchored rectangles bounds the normalized
oscillation beyond level \(l_0\) by
\(O(\sum_{l\ge l_0}(l+1)2^{-l/4})\). For points in neighbouring
cells use also the intervening grid steps, which use one interval
of level \(l_0\) in one of the two coordinates. Let \(l_0\to\infty\)
through integers. Theorem~\ref{th:emp} and Borel--Cantelli give
asymptotic equicontinuity of the normalized fields at dyadic times.
For all \(N\) use the restriction \(s\mapsto Ns/M\) from the next
dyadic horizon \(M\) and the bounded normalization ratio. The
fields vanish at \(s=0\). These facts give relative compactness
with continuous limits by the usual finite-grid argument and show
that bilinear interpolation changes the normalized fields by \(o(1)\).

For a fixed grid of arc endpoints \(t_i\), Theorem~\ref{th:lil}
applies to the vector of the tests \(\one_{z<t_i}-t_i\).
The difference between its time interpolation and the raw normalized
field vanishes uniformly. Its covariance is the Gram matrix \(Q\)
of \(b_i(y)=\one_{y<t_i}-t_i\) in \(L^2[0,1]\). The restriction
of \(\mathcal H\) is precisely \(Q^{1/2}\calK_d\), where \(d\)
is the grid size. To see this, project \(g(x,\cdot)\) onto the
span of the \(b_i\) and use an orthonormal basis there. The matrix of
the resulting linear map to the grid has product with its transpose
equal to \(Q\), hence sends the unit ball of derivative functions
onto the same set as \(Q^{1/2}\), by singular value decomposition.

Intersect the probability-one statements for the nested dyadic
arc grids. Every limit has each of its grid restrictions in the
corresponding projection of \(\mathcal H\), hence belongs to
\(\mathcal H\) by compactness. Conversely each member is approximated
on each fixed grid infinitely often, so a diagonal choice and
equicontinuity give a subsequence converging uniformly to it.
The largest norm of a kernel at \(s=1\) is
\(\max_t\sqrt{t(1-t)}=1/2\). This proves \eqref{eq:ks}.
\end{proof}

%% file: empirical-laws.tex
\section{Extremes of the empirical distribution}\label{sec:empmax}

For the polynomial and angles in \eqref{eq:emp} set
\[
  T_n(t)=\sum_{m\le n}(\one_{z_m<t}-t),\qquad
  R_n(g)=\frac{2}{\sqrt n}\sup_{0\le t\le1}g(T_n(t)).
\]
As in Theorem~\ref{th:de}, \(g(y)=y\) or \(|y|\), with \(\nu=1\)
or \(2\). The factor two makes the largest pointwise Gaussian
standard deviation equal to one. Define
\[
       v_J(x)=\sqrt{2(\log J+\log\log J+x)}
\]
for fixed \(x\) and sufficiently large \(J\).

\begin{thm}\label{th:empmax}
For \(J=\log N\),
\begin{equation}\label{eq:empde}
    \PP\{\max_{n\le N}R_n(g)\le v_J(x)\}
                     \longrightarrow \exp(-\nu e^{-x}) .
\end{equation}
For an eventually nondecreasing positive boundary \(b\),
the event \(R_n(g)>b(n)\) infinitely often has probability zero or
one according as
\begin{equation}\label{eq:empint}
               \int^\infty b(t)^2 e^{-b(t)^2/2}\,\frac{dt}{t}
\end{equation}
converges or diverges.
\end{thm}

For independent observations the integral in \eqref{eq:empint}
is the classical empirical upper and lower class test, with the
factor two accounted for in \(R_n\). See Chung \cite{Chung49} and
Chan and Lai \cite[Corollary~4.3]{CL}. We give a direct Gaussian
calculation for the local constant in \eqref{eq:empde}. It is a
special case of the type of maximum along a manifold studied in
\cite[Section~2.3]{CL}. The dependence between samples of the
multiplicative function is treated separately.

\subsection{The cost of maximizing over arcs}

Let \(Y(s,t)=2e^{-s/2}K(e^s,t)\). The field is stationary in \(s\)
and has pointwise variance \(4t(1-t)\). We claim that for fixed \(h>0\),
\begin{equation}\label{eq:Ktail}
  \PP\left\{\sup_{\substack{0\le s\le h\\0\le t\le1}}g(Y(s,t))>u\right\}
                 \sim \frac{\nu h}{2}u^2 e^{-u^2/2}.
\end{equation}
We first take the one-sided event.

On any rectangle of fixed time length the increment variance of \(Y\)
is \(O_h(|s-s'|+|t-t'|)\), by its covariance. We may therefore
approximate \(Y\) on a mesh of width at most \(u^{-8}\) in both
directions with uniform error \(1/u\), outside probability
\(O_h(\exp(-c u^6))\). Indeed, use dyadic levels starting at mesh
comparable to \(u^{-8}\). At refinement \(l\) bound the increments
on the edges by \(c' u^{-1}2^{-l/4}\). A union bound over
\(O_h(u^{16}4^l)\) edges costs at most this factor times
\(2\exp(-c'' u^6 2^{l/2})\). Choose \(c'\) small and telescope.
This also bounds oscillations over adjacent cells.

Write \(y=\log(t/(1-t))\). The endpoints \(t=0,1\) contribute zero.
Put \(w=(\log u)/u\). Outside \(|y|\le w\) the variance drops by
at least \(c w^2\), also on the nearest mesh points with a smaller
constant. The mesh bound gives a contribution
\(O_h(u^{16}\exp(-u^2/2-c_1''\log^2 u))\) plus the mesh failure
probability. We may hence work on the strip \(|y|\le w\).
On dividing \(Y\) by \(2\sqrt{t(1-t)}\) there, the normalized field
\(X_0(s,y)\) has correlation
\begin{equation}\label{eq:corfield}
          \exp\big(-(|s-s'|+|y-y'|)/2\big).
\end{equation}
The new threshold is \(u\cosh(y/2)\).

For fixed \(a>0\) compare \(X_0\) to
\[
            X_a^*(s,y)=(U_a(s)+V_a(y))/\sqrt2
\]
where \(U_a,V_a\) are independent stationary standard Gaussian
Ornstein--Uhlenbeck processes of correlation \(e^{-a|t-t'|}\).
If the two coordinate distances are \(r,d\), the correlation of
\(X_a^*\) is
\[
       e^{-a(r+d)/2}\cosh(a(r-d)/2).
\]
For \(a=1\) it dominates \eqref{eq:corfield}. For \(a>1\) it is
bounded above by \eqref{eq:corfield} on a sufficiently short fixed
time interval and the shrinking strip, since
\(\log\cosh z\le z^2/2\). Larger correlations decrease the probability
of crossing, also with these nonconstant thresholds. To see the sign
on a finite grid, interpolate the two covariance matrices linearly
and smooth the indicators of the lower half-lines by decreasing
smooth functions with values in \([0,1]\). The derivative of the
expected product is half the sum of covariance derivatives times
expected mixed partial derivatives, by Gaussian integration by parts.
The diagonal changes vanish and the mixed derivatives for different
coordinates are nonnegative. One may add a common small independent
noise before differentiating and take limits. Pass to dense grids
by continuity.

It remains to show that for \(X_a^*\) on the strip the probability
of crossing is asymptotic to
\begin{equation}\label{eq:sep}
                          (a^2h/2)u^2 e^{-u^2/2}.
\end{equation}
This will give the lower bound with \(a=1\) on the full time interval,
and the upper bound by subdividing the time interval for fixed \(a>1\)
and then letting \(a\downarrow1\).

Write \(M_a=\max_{[0,h]}U_a\). Given \(M_a=x\), the event for \(V_a\)
is crossing
\[
   b_x(y)=v+\sqrt2u(\cosh(y/2)-1),\qquad v=\sqrt2u-x .
\]
It suffices to take \(|x-u/\sqrt2|\le\log u\). Indeed
\(\PP(M_a>x)\sim ahx\phi(x)\) by time rescaling in
Lemma~\ref{lem:ou}. An upper bound \(O_{a,h}((1+x)e^{-x^2/2})\)
for \(x\ge0\) holds also for the other maximum on the strip.
Outside \(0\le x\le\sqrt2u\), one maximum must exceed \(\sqrt2u\).
Partition the remaining range outside the indicated central interval
into intervals of size at most \(1/u\), using \(O(u^2)\) pieces.
Independence and
\((x^2+v^2)/2=u^2/2+(x-u/\sqrt2)^2\) give a negligible contribution.

Uniformly in the central interval the stationary expected time above
\(b_x\) on \([-w,w]\) is
\begin{equation}\label{eq:Kocc}
 I_x=\int_{-w}^w\overline\Phi(b_x(y))\,dy
          \sim \frac{\sqrt{8\pi}}u\,\overline\Phi(v).
\end{equation}
Use \(z=uy\), Mills' ratio and
\((b_x(y)^2-v^2)/2=(1+o(1))z^2/8\) on the strip.
The same asymptotic holds up to \(2w\) on the right. The contribution
to \(I_x\) from a start above the boundary is at most
\(2w\overline\Phi(b_x(-w))=o(I_x)\).

After a first hit at \(y_0\in[-w,w]\), the conditional probability of
being above the boundary a time \(t>0\) later is
\[
 \overline\Phi\left(
       \frac{b_x(y_0+t)-e^{-at}b_x(y_0)}{\sqrt{1-e^{-2at}}}
                      \right).
\]
For \(0<t\le3w\) the argument is
\((1+o(1))v\sqrt{at/2}\) uniformly, because \(b_x(y_0)\sim v\)
and the boundary derivative is \(O(\log u)\) up to \(4w\).
Its integral in \(t\) over either \([0,w]\) or \([0,3w]\) is
asymptotic to \(1/(av^2)\). For the occupation on \([-w,w]\)
use the longer bound after a hit. For the upper bound on hits
integrate occupation to \(2w\), allowing at least \(w\) after each
hit. The strong Markov property as in Lemma~\ref{lem:ou} now gives
the conditional crossing probability
\[
        (1+o(1))av^2 I_x=(1+o(1))\sqrt2 a\,e^{-v^2/2}.
\]
The starting probability is negligible. The same calculation with
the boundary increased by \(u^{-2}\) handles strict crossings.

Integrate this estimate against \(M_a\). Integration by parts on the
central interval uses the derivative \(v e^{-v^2/2}\) with respect
to \(x\). The endpoint terms are negligible by the tail estimate for
\(M_a\). The resulting equivalent is
\[
 \sqrt2 a^2 h \int_{|x-u/\sqrt2|\le\log u}
       x v\,\phi(x)\,e^{-v^2/2}\,dx
       \sim \frac{a^2h}{2}u^2 e^{-u^2/2},
\]
since \(xv\sim u^2/2\) there. This is \eqref{eq:sep}.
Finally opposite signs on a fixed rectangle have joint exceedance
probability \(o(u^2e^{-u^2/2})\) by the mesh bound and the
nonpositive signed covariances, as in Lemma~\ref{lem:ou}.
This proves \eqref{eq:Ktail}.

\subsection{The block and point comparisons}

\begin{proof}[Proof of Theorem~\ref{th:empmax}]
At level \(u=v_J(x)+o(1/v_J(x))\) we have
\(J u^2 e^{-u^2/2}/2\to e^{-x}\). Formula \eqref{eq:Ktail} at lengths
one and two gives \eqref{eq:adjacent} for the block maxima of \(Y\).
For blocks separated by at least one unit, all covariances are bounded
in absolute value by \(e^{-1/2}\). The same mesh estimate and normal
sum tail as for \eqref{eq:separated} give a bound \(O(J^{-1-c})\)
for some \(c>0\), since polynomial factors in \(u\) are harmless.

Here a full bridge is the state at a given time. For events on
intervals separated by \(d>0\), the same \(O(e^{-d/2})\) mixing bound
as in Section~\ref{sec:records} holds, for the following reason.
First restrict to a finite grid of arc endpoints. After removing zero
directions and whitening the covariance, the time process is a vector
of independent standard Ornstein--Uhlenbeck processes of rate \(1/2\).
The transition over \(d\) has norm at most \(\rho=e^{-d/2}\)
on centred \(L^2\) of the standard Gaussian law, independently of
dimension. Indeed on a product of Hermite polynomials of total degree
\(l\) its eigenvalue is \(\rho^l\), by the generating function
\(e^{tx-t^2/2}\) and the representation
\(x\mapsto\rho x+\sqrt{1-\rho^2}\,Z\). These products are complete,
for a function orthogonal to polynomials has identically zero Gaussian
Laplace transform by its power series, hence zero Fourier transform.
Condition the two events at the gap endpoints and use
Cauchy--Schwarz on the centred conditional probabilities. Pass to
dense grids for block maxima. This avoids any dimension-dependent
density comparison. The proof of \eqref{eq:factorial} now applies.

Use Theorem~\ref{th:emp} on any fixed number of full blocks with
\(\log n\in[j,j+1]\), taking horizons \(\lceil e^{j+1}\rceil\).
The error on a block after division by \(\sqrt n/2\) is at most a
constant times the error in \eqref{eq:kiefer}. The logarithms of
the integer samples have gaps \(O(e^{-j})\), including the distances
to the ends of the block. The Gaussian modulus estimate used in
proving \eqref{eq:Ktail}, now with \(u\) replaced in the mesh estimate
by \(e^{j/10}\), makes this discretization error exponentially small
in \(j\) with smaller failure probability than any inverse power of
\(j\). Thus the factorial moments transfer on
\(\delta J\le j<J\). Remove the early blocks as in
Section~\ref{sec:records}, using Corollary~\ref{cor:emp} at the very
beginning. This proves \eqref{eq:empde}.

For the integral test the convergence argument of
Theorem~\ref{th:integral} uses \eqref{eq:Ktail} instead of
Lemma~\ref{lem:ou}, and \eqref{eq:ks} for the early upper bound.
For divergence use the same truncation
\(u_j=\max(b(e^{j+1}),\sqrt{\log j})\le2\sqrt{\log j}\)
on the retained blocks. The corresponding divergent sum is
\(\sum_j u_j^3\overline\Phi(u_j)\).
Take the same grid in log time with \(V_n=n\), and also the grid
\(y=k/u_j^2\) for integers \(|k|\le u_j\) in the logit coordinate
\(y=\log(t/(1-t))\). At each such point ask for a positive crossing
of level \(u_j\) by \(2T_n(t)/\sqrt n\). Its standard normal
comparison level is \(u_j\cosh(y/2)=u_j+O(1/u_j)\).
Thus each hit has probability asymptotic to its own normal tail,
comparable to \(\overline\Phi(u_j)\), and there are \(\asymp u_j^3\)
points.

Within one block the correlation \eqref{eq:corfield} gives joint
probability \(O(\overline\Phi(u_j)e^{-c d'})\) plus summable coupling
errors at grid distance \(d'\ge1\) in the sum of the two integer
coordinate distances. Indeed \(1-\rho\gg d'/u_j^2\), as both
coordinate distances in real units are bounded. There are \(O(d')\)
neighbours at this distance. Between different blocks the near-pair
estimates in Theorem~\ref{th:integral} still apply, with only extra
powers of \(\log j\) in the number of neighbours. For
\(j+20\log j<i\le40Dj\) the two actual marginal normal tails may be
used in the product bound. Their product is
\(\gg_D j^{-4}/\log j\) since the adjustment to each threshold is
\(O(1/u_j)\) or \(O(1/u_i)\), whereas the correlation is
\(O(j^{-10})\).
For still later blocks use \eqref{eq:far}. Its proof allows different
tests at the two horizons, here the respective centred indicators
divided by \(\sqrt{t(1-t)}\), since the bounds are uniform, the
two leading variances are one, and removal of the late bad arguments
separates the labels at the two horizons. This gives the same
second moment conclusion. Positive crossings suffice for divergence
also for the two-sided statistic.
\end{proof}

\subsection{Small empirical fluctuations}

Let \(p(r)=\PP\{\|K\|_{\infty,[0,1]^2}\le r\}\).
For \(N>e\) define \(r_N>0\) by \(p(r_N)=1/\log N\).
This normalization avoids any assumption on the existence of an
exact small-deviation constant for \(K\).

\begin{thm}\label{th:smallemp}
In the setting of Theorem~\ref{th:emp}, almost surely
\[
  \liminf_{N\to\infty}
     \frac{\max_{n\le N}\sup_{0\le t\le1}|T_n(t)|}{\sqrt N\,r_N}=1 .
\]
\end{thm}

\begin{proof}
First \(p(r)>0\) for each \(r>0\). Two independent copies have
positive probability of both lying in some common ball of radius
\(r/\sqrt2\), by separability. Their difference divided by
\(\sqrt2\) has the law of \(K\). The function \(\phi=-\log p\)
is convex. On any finite grid write the field as a linear image
of a standard Gaussian vector \(Z\). Multiply its density by the
indicator of the convex set where all the absolute linear forms
are at most \(r\) and \(0\le r\le R\). Pr\'ekopa's marginal theorem
\cite[Theorem~3.3]{SW} gives log-concavity in \(r\). Now use
increasing finite grids with dense union and let \(R\to\infty\).
Thus \(\phi\) is continuous on \((0,\infty)\), tends to infinity
at zero by any nondegenerate coordinate, and decreases strictly
to zero since it is convex, positive and tends to zero.
The section at \(t=1/2\) is a Brownian motion divided by two.
Hence \eqref{eq:ball} gives \(r_N\gg(\LL N)^{-1/2}\).

On \(\{\|K\|_\infty\le r\}\) the two independent fields of increments
on the half time intervals have norms at most \(2r\). Scaling gives
\(p(r)\le p(2\sqrt2\,r)^2\). The chord from \(r\) to \(2\sqrt2\,r\)
then gives, with \(c=1/(2(2\sqrt2-1))\) and \(0<\delta<1\),
\[
 \phi((1-\delta)r)\ge(1+c\delta)\phi(r),\qquad
 \phi((1+\delta)r)\le(1-c\delta)\phi(r).
\]
Since \(\phi(r_N)=\LL N\), Theorem~\ref{th:emp} bounds the
probability of a maximum at most \((1-\delta)\sqrt N\,r_N\)
by \(O((\log N)^{-1-c\delta/2})\). These bounds are summable
on \(N=\lfloor q^j\rfloor\) for \(q>1\). Between successive
horizons the numerator increases and \(r_N\) decreases.
Letting \(q\downarrow1\) and \(\delta\downarrow0\) along sequences
proves the lower bound.

For \(N_j=j^j\) use the events
\[
   \max_{N_{j-1}\le n\le N_j}\sup_t
       |T_n(t)-T_{N_{j-1}}(t)|\le (1+\delta)\sqrt{N_j}\,r_{N_j}.
\]
Their Gaussian analogues are independent and have probabilities
at least \((\log N_j)^{-1+c\delta}\) by time scaling. On
\(J\le j\le 2J\) these probabilities sum to infinity as \(J\)
increases. Theorem~\ref{th:emp} with \(X=J^J\) and \(B=3\) gives the single and double comparisons
\eqref{eq:second}. Indeed one simply subtracts the field at the
start of each block. After scaling to unit time the radii are
\((1+\delta)r_{N_j}/\sqrt{1-N_{j-1}/N_j}\) up to
\(O((\log X)^{-a})\). On \(y\ge (1+\delta/2)r_{N_j}\)
the absolute slopes of \(\phi\) are at most
\(2\LL N_j/(\delta r_{N_j})\) by convexity, so the change in each
log probability is \(o(1)\), uniformly. As in the proof of
Theorem~\ref{th:chung} there are infinitely many hits almost surely.
Corollary~\ref{cor:emp} makes the preceding maximum
\(O(\sqrt{N_{j-1}\LL N_{j-1}})=o(\sqrt{N_j}\,r_{N_j})\)
almost surely. Let \(\delta\) decrease to zero.
\end{proof}

For the size of this quantile one can use the two-dimensional
Brownian sheet estimate of Talagrand \cite{Talagrand}, also stated
in \cite[Theorem~1.1, \(d=2\)]{BNU}. With \(p_{\mathbb B}\) the
unit-square small-ball probability for the sheet and \(p_W\) the
corresponding one for Brownian motion on the unit interval,
\[
  p_{\mathbb B}(r/2)\le p(r),\qquad
  p(r)p_W(r)\le p_{\mathbb B}(2r).
\]
The first inequality uses \(\|K\|\le2\|\mathbb B\|\). The second
uses \(\mathbb B(s,t)=K(s,t)+t\mathbb B(s,1)\), whose two terms are
independent by Gaussianity and zero cross-covariance. Since
\(-\log p_{\mathbb B}(r)\asymp r^{-2}\log^3(1/r)\) and
\(-\log p_W(r)\asymp r^{-2}\), this gives
\[
             r_N\asymp\frac{(\log\log\log N)^{3/2}}{\sqrt{\LL N}}.
\]
Only the rougher one-dimensional lower bound on \(r_N\) was used
in the proof of Theorem~\ref{th:smallemp}.

%% file: sieve.tex
\section{How far the square-divisor sieve reaches}\label{sec:sieve}

The main argument for complete signs requires only \eqref{eq:H}.
Here we give two further routes to that estimate. The first uses the
quartic estimates in \cite{OAquartic}, independently of the moving
form input. The second uses a recent height inequality as an explicit
hypothesis and gives a stronger spacing conclusion. Neither route is
needed for Theorem~\ref{th:opening}.

\subsection{From large primes to square divisors}

Suppose \(P\) is separable. It suffices that, for some fixed
\(0<\xi<1/2\) and \(\delta>0\), every primitive irreducible factor
\(F\), taken with positive leading coefficient, satisfy
\begin{equation}\label{eq:prime}
 \#\{X<n\le2X:\exists p\ge X^{1-\xi}\text{ prime},
                           \ p^2\mid F(n)\}\ll_F X^{1-\delta}.
\end{equation}
In fact, let \(b>\sqrt M\) with \(b^2\mid P(n)\), \(n\le M\).
If \(b\) has a prime factor exceeding \(M^{1-\xi}\), the prime
avoids the fixed content and pairwise resultants for large \(M\).
Its square divides one of the factors. Sum \eqref{eq:prime} over
dyadic argument intervals up to \(M\), decreasing \(\delta\) to be
less than one if needed. Otherwise multiply prime factors of \(b\)
with multiplicity until first reaching \(M^{\xi/2}\). The product
\(l\) lies in \([M^{\xi/2},M^{1-\xi/2}]\) and \(l^2\mid P(n)\).
Summing \eqref{eq:crt} over these \(l\) costs
\(O(M^{1-\xi/2+o(1)})\). This proves \eqref{eq:H}.

\subsection{Which short intervals work for complete signs?}

Write \(\sigma=1/5-2/90935\).
\begin{prop}\label{prop:short}
Let \(J=(b,b+M]\) with \(N=b+M\), and fix \(\eps>0\).
For a separable \(P\) of degree at least two,
let \(d'\) be the largest degree of an irreducible factor.
Then \eqref{eq:localH} holds for some \(\alpha_0>0\)
when \(M\) satisfies the lower bound in the table.
\[
\begin{array}{c|ccc}
 d'&1&2&3\\ \hline
 \text{lower bound on }M&
 N^{\sigma+\eps}&N^{2/3+\eps}&N^{12/13+\eps}.
\end{array}
\]
\end{prop}
\begin{proof}
If \(M\ge N/2\), use \eqref{eq:H} up to \(N\) and
\eqref{eq:crt} for square divisors \(l^2\) with
\(\sqrt M<l\le\sqrt N\). For \(d'=3\) the same argument works
in the claimed range, choosing \(\alpha_0'\) in the global estimate
arbitrarily close to \(1/13\). The extra range of \(l\) costs
\(O(N^{1/2+o(1)})\) on \(J\).
Henceforth \(b>N/2\). The divisor selection preceding the proposition,
with \(M\) as interval length, reduces the problem to primes
\(p\ge M^{1-\xi}\) with \(p^2\mid F(n)\) for individual factors.
We choose \(\xi>0\) sufficiently small in terms of \(\eps\).

For \(d'=2\), linear factors are too small for such a square.
For quadratic \(F\) write \(F(n)=w p^2\) with
\(0<|w|\ll_P N^2/M^{2-2\xi}\). Lemma~\ref{lem:fibre} costs
\(N^{o(1)}\) arguments per \(w\). Since \(M^{3-2\xi}\) exceeds
\(N^2\) by a power of \(N\), this suffices.

Suppose \(d'=1\). The positive values of each linear factor on \(J\)
lie in an interval \(I\) of length \(H\asymp_P M\) at height
\(\asymp_P N\). We can count all integers there, ignoring the
progression. We convert a squarefree density estimate into an estimate
for large squares, including those in integers having small square
factors too.

Set \(T=N^\tau\), with \(0<\tau<\min(\eps/8,\sigma/10)\).
Integers \(m\in I\) for which
\[
             a(m)=\prod_{p\le T}p^{\lfloor v_p(m)/2\rfloor}>T
\]
have a square divisor \(d^2\) with \(T<d\le T^2\). This costs
\(O(H/T+T^2)\) by summing over \(d\).
For \(a=a(m)\le T\), the integer \(m/a^2\) has no square prime
factor at \(p\le T\). Any prime under consideration exceeds \(T\),
so its square persists in \(m/a^2\).

For each \(1\le a\le T\) write \(I_a=I/a^2\), \(H_a=H/a^2\),
\(Y_a=N/a^2\). We have \(H_a\ge Y_a^{\sigma+\eps/2}\) for large
\(N\). By \cite[Theorem~1.1]{Pandey},
\[
         \sum_{l\in I_a\cap\Z}\mu^2(l)
               =6H_a/\pi^2+O(H_a N^{-c'})
\]
for some \(c'>0\) depending on \(\eps\). Indeed, partition from
the left into pieces starting at \(x\asymp_P Y_a\) of length
\(x^{\sigma+\epsilon'}\), with \(0<\epsilon'<\min(\eps/4,1/90935)\).
The cited theorem saves \(x^{\epsilon'/10^{25}}\) on each full piece.
Endpoint costs are \(O(1)\) per piece and the last remainder has
length \(O_P(Y_a^{\sigma+\epsilon'})\).

The number in \(I_a\) with no \(p^2\) divisor for \(p\le T\) is
\[
             6H_a/\pi^2+O\big(N^{o(1)}(H_a/T+T^2)\big).
\]
To see this sum \(\sum_{d\le T,\ d^2\mid l}\mu(d)\) over the
interval. The sum equals the desired indicator at each \(l\)
with \(a(l)\le T\), and is bounded by the divisor function otherwise.
The preceding intermediate-divisor argument counts the exceptions.
The main term follows from
\(\sum_{d\le T}\mu(d)/d^2=6/\pi^2+O(1/T)\).
Subtract the squarefree count and sum over \(a\le T\). Including the
initial exceptions, the cost is
\[
              \ll H N^{-c'}+N^{o(1)}(H/T+T^3),
\]
a power saving relative to \(M\). This proves the last case.
\end{proof}

For the opening example \(P(n)=n^2+1\) one may take
\(M\ge N^{7/12+\eps}\). Indeed the large primes then exceed
\(\sqrt N\) for small enough \(\xi\).
Heath-Brown's auxiliary count \(M(E,F)\) in \cite[pp.~3--4 and
end of Section~5]{HB} bounds the number of triples with
\(e^2 f=n^2+1\), \(e\asymp E\), \(f\asymp F\) in the ranges
\(N^{1/2}\ll E\ll N^{3/4}\), \(N^{1/2}\ll F\ll N\),
\(E^2F\asymp N^2\), by \(O_\epsilon(N^{7/12+\epsilon/2})\).
Use \(e=p\) there. For \(E>N^{3/4}\) use Lemma~\ref{lem:fibre}
for \(O(N^{1/2})\) choices of \(f\). The dyadic costs are absorbed
by the spare exponent.

\subsection{Quartic factors}

\begin{prop}\label{prop:quarticsieve}
Using the estimates of \cite{OAquartic}, \eqref{eq:H} holds for
separable \(P\) with all irreducible factors of degree at most four.
\end{prop}
\begin{proof}
Use \(\xi=10^{-6}\). Linear factors cannot have such a prime square
in nonzero values for large \(X\). Degrees two and three follow from
\cite[Proposition~3.6]{BWX}, since \(X^{1-\xi}>\sqrt{2X}\)
eventually. For degree four, \cite[Proposition~1.4]{OAquartic}
gives \eqref{eq:prime} for \(p>X\). The extension below \(X\) is
stated in \cite[Proposition~12.2]{OAquartic} for \(X^4+1\) as
polynomial. We spell out why the same argument applies to a fixed
primitive irreducible quartic \(F\).

On dyadic prime intervals with lower endpoint \(X^\zeta\),
\(1-\xi\le\zeta\le1\), use the general number-field argument of
\cite[\S11.2]{OAquartic}, in its quartic case. In the factorization
of \cite[Lemma~4.1]{OAquartic}, the finitely many primes dividing the
leading coefficient, the indicated discriminant or the order index
are still absent for large \(X\). The chosen prime ideal has norm \(p\),
and its square divides the ideal of \(cn-c\theta\) for the leading
coefficient \(c\) and root \(\theta\) of \(F\). The ideal-class
correction and balancing by units are unchanged. In a fixed ideal
case the first factor determines \(p\), and each of the at most four
root classes modulo \(p^2\) contains at most one argument because
\(p^2\ge X^{2-2\xi}>X\). Thus the selected-point multiplicity bound
and both coordinate bounds of that lemma hold on this range. No
principal ideal assumption or explicit cyclotomic factorization is
used.

The remaining input of \cite[\S11.2]{OAquartic} consists of the
coordinate bounds, the general quartic estimates in Sections 5--9
there, and strict inequalities in the parameter calculation. In the
notation of \cite[\S10 and Appendix~A.1]{OAquartic} one may use mode
\(Q\), with
\[
 \eta_-=1-\xi,\quad \eta_+=3001/3000,\quad
 b_-=2999/1500,\quad b_+=2+2\xi,
\]
\[
 t_*=\tfrac12,\quad w=24809/100000,\quad \tau=1/50000 .
\]
These cover \(\zeta\) and \(4-2\zeta\). The exact calculation in
that appendix gives positive margins \(1941/100000\) for the lattice
sum and \(15319/120000\) for deleting infinite fibres, after the
\(\tau\) allowances. All these inequalities depend only on the
degree and interval endpoints. The global deletion of
\cite[Proposition~8.2]{OAquartic} costs \(O_F(X^{1/5})\) once.
The remaining selected points therefore have a fixed power saving
on each dyadic prime interval by the summation in that Section 11.2.
Absorb the \(O(\log X)\) intervals by reducing the exponent.
This verifies precisely the extra part of \eqref{eq:prime} needed here.
\end{proof}

\subsection{A spacing principle for fixed polynomials}

For a binary form \(F\) with integral coefficients let \(h(F)\) be
the logarithm of the maximum absolute coefficient after dividing
out its content. We isolate the following rational specialization of
\cite[Theorem~B, p.~2]{OAabc}.

\begin{hyp}[Moving binary forms]\label{hyp:moving}
For each fixed integer \(r\ge3\) and \(\eps>0\) there is a constant
\(C_{r,\eps}\) such that every squarefree homogeneous binary form
\(F\in\Z[U,V]\) of degree \(r\) and every integer \(n\ge2\) with
\(F(n,1)\ne0\) satisfy
\begin{equation}\label{eq:moving}
 (r-2-\eps)\log n
 \le \log\rad|F(n,1)| +C_{r,\eps}(1+h(F)).
\end{equation}
\end{hyp}

Indeed for the field \(\Q\) and point \((n:1)\) the height is
\(\log n\), the logarithmic root discriminant is zero, and the
truncated counting term is the logarithm of the radical of the
primitive value. Including the content can only increase the right
side. The uniformity in \(F\) will be used at fixed \(r\).

\begin{prop}\label{prop:space}
Assume Hypothesis~\ref{hyp:moving}. For a fixed nonconstant separable
\(P\in\Z[X]\) and every \(\xi>0\), there exist \(\delta>0\) and
\(C_{P,\xi}\) such that every subinterval of \([X,2X]\) of length
\(X^\delta\) contains at most \(C_{P,\xi}\) integers \(n\) with
\(b^2\mid P(n)\) for some integer \(b>X^\xi\). In particular
\eqref{eq:H} holds in every degree. So does \eqref{eq:localH}
for every interval of length \(M\ge (b+M)^\rho\), for each fixed
\(0<\rho\le1\), with constants allowed to depend on \(\rho\).
\end{prop}
\begin{proof}
Let \(d=\deg P\) and choose a fixed \(t\) with \(t\xi>1\) and
\(td\ge2\). There are only finitely many nonzero integer differences
of roots of \(P\). From more than a fixed number of exceptional
arguments in such an interval we could greedily choose \(t\) avoiding
these differences between any two. Write them as \(n+h_i\) with
\(0\le h_i\le X^\delta\), taking \(n\) the least. Then
\[
        F(U,V)=V\prod_{i=1}^t V^d P(U/V+h_i)
\]
is a squarefree form of degree \(td+1\), with
\(h(F)\le O_{P,t}(1)+td\,\delta\log X\).
All its selected values are nonzero for large \(X\).
Since \(b^2\mid a\) implies \(\rad|a|\le |a|/b\),
\[
             \rad|F(n,1)|\ll_{P,t} X^{td-t\xi}.
\]
In \eqref{eq:moving} first choose \(0<\eps<t\xi-1\), then take
\(\delta>0\) so small that
\(C_{td+1,\eps}td\,\delta<t\xi-1-\eps\).
The resulting contradiction proves the local claim. With
\(\xi=1/2\) cover each dyadic interval by \(O(X^{1-\delta})\)
such intervals, taking \(\delta<1\). Summing up to \(M\) proves
\eqref{eq:H}. For the local claim take \(\xi=\rho/2\),
\(N=b+M\) and use only \(n\ge\sqrt M\), since smaller arguments
cost \(O(\sqrt M)\). On each dyadic interval \((X,2X]\) that
meets this range, a divisor \(l>\sqrt M\) satisfies \(l>X^\xi\).
Cover its intersection with \(J\cap[\sqrt M,N]\) by
\(O(1+M/X^\delta)\) intervals of length \(X^\delta\) in
\([X,2X]\). Here \(X\ge\sqrt M/2\), and there are only
\(O_\rho(\log M)\) dyadic intervals, yielding the desired saving.
No effective threshold is asserted.
\end{proof}

\subsection{The squarefree clock on a moving interval}

Suppose \eqref{eq:localH} holds on \(J=(b,b+M]\) in the ranges
of Section~\ref{sec:setup}. Write \(\rho_P(l)\) for the number of roots
modulo \(l\), and set
\(v_P=\prod_p(1-\rho_P(p^2)/p^2)\).
Then, uniformly in \(0\le t\le1\),
\begin{equation}\label{eq:density}
 \#\{b<n\le b+Mt: |P(n)|\ \text{squarefree}\}
   = Mtv_P
      +O\big(M^{1-\alpha_0+o(1)}+M^{1/2+o(1)}\big).
\end{equation}
Indeed, for nonzero values truncate
\(\sum_{l^2\mid P(n)}\mu(l)\) at \(l\le\sqrt M\). By
\eqref{eq:localH} on the whole interval the error on any prefix costs
\(O(M^{1-\alpha_0+o(1)})\), since the values are polynomially bounded
in \(M\) and each has \(M^{o(1)}\) divisors. We can include the
finitely many roots in evaluating the truncated sum at cost
\(O_P(\sqrt M)\). The class count \(\rho_P(l^2)\ll_P d^{\omega(l)}\)
from \eqref{eq:crt} gives \(O(M^{1/2+o(1)})\) for the sum of the
endpoint errors and the tail of the main series. The Chinese remainder
theorem gives the product. It is positive if no prime square divides
every value, since \(\rho_P(p^2)\le d\) outside finitely many primes.

Thus the unweighted model \(\sgnR\) on this whole interval,
divided by \(\sqrt M\), has a Brownian limit with variance rate given
by that product. Indeed \eqref{eq:density} gives the uniform clock
limit and Theorem~\ref{th:couple} compares the paths, as in
Corollary~\ref{cor:stable}. For initial segments this also supplies
\eqref{eq:linear}. The comparison theorem in model \(\sgnR\) itself
uses only the given support.